\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{cite}
\usepackage{enumerate}
\ifdefined\XeTeXversion\else
\usepackage{microtype}
\fi
\usepackage[
colorlinks=true,
linkcolor=blue,
citecolor=blue,
urlcolor=blue,
]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\K}{\mathbb K}
\newcommand{\N}{\mathbb N}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ran}{\operatorname{ran}}

\title[Complementable universality in an Orlicz space]{A non-Hilbertian Orlicz sequence space complementably universal for its subspaces}
\author[L. Sun]{Longfa Sun}
\address[L. Sun]{Hebei Key Laboratory of Physics and Energy Technology, School of Mathematics and Physics, North China Electric Power University, Baoding 071003, China}
\email{sun.longfa@ncepu.edu.cn}

\thanks{
This work is supported by the Fundamental Research Funds for the Central Universities (Grant No. 2025MS178).}

\expandafter\providecommand\csname subjclassname@2020\endcsname{\textup{2020} Mathematics Subject Classification}
\subjclass[2020]{Primary 46B03; Secondary 46B07, 46B08}
\keywords{Complementable universality, Orlicz sequence spaces, symmetric bases, local unconditional structure, ultrapowers}

\date{}

\begin{document}

\begin{abstract}
We answer Question~13 of Johnson and Szankowski by constructing a reflexive Orlicz sequence space $X$ with a $1$-symmetric basis such that $X$ is not isomorphic to a Hilbert space and every closed subspace of $X$ has a complemented isomorphic copy in $X$. More precisely, there is a constant $C_\ast$ such that for each closed subspace $Y$ of $X$ there are bounded linear operators
\[
A\colon Y\to X,\quad B\colon X\to Y,\quad BA=I_Y,\quad \|A\|\|B\|\le C_\ast.
\]
The finite-dimensional part of the proof already yields a uniform bound on the Gordon--Lewis local unconditional structure constants of all closed subspaces of $X$. This answers a question recalled by Komorowski and Tomczak-Jaegermann. We construct the finite-dimensional factorizations using best coordinate approximations in the Euclidean norm. We pass to closed subspaces by decomposing an ultrapower of $X$ into a coordinate part and a Hilbert space.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The classical Lindenstrauss and Tzafriri \cite{LT} Theorem stated that a Banach space is isomorphic to a Hilbert space if each of its closed subspaces is complemented. It is interesting to ask: what happens if we allow each subspace to be replaced by an isomorphic copy in the same space? A Banach space $X$ is complementably universal for its subspaces if every closed subspace $Y$ of $X$ is isomorphic to the range of a bounded projection on $X$. In the terminology of Johnson and Szankowski \cite[Section~1]{JSII}, this means that the identity on each $Y$ factors through $X$. Indeed, given an isomorphism $A$ from $Y$ onto the range of a bounded projection $P$ on $X$, we may take
\[
B:=A^{-1}P\colon X\to Y,\quad BA=I_Y.
\]

Johnson and Szankowski asked in \cite[Question~13, p.~1999]{JS} whether a non-Hilbertian space with a symmetric basis can be complementably universal for its own subspaces. Two results of theirs bear on this question.

Oikhberg had asked the same question for separable infinite-dimensional spaces without the symmetry assumption \cite[p.~1998]{JS}. Johnson and Szankowski \cite[Theorem~4.1]{JS} constructed a non-Hilbertian $\ell_2$-sum of finite-dimensional spaces which is complementably universal for the subspaces of all its quotients.

Their other result concerns approximation by finite-rank operators. Johnson and Szankowski \cite[p.~1998]{JS} observed that if a separable space $X$ has the bounded approximation property and is complementably universal for its subspaces, then $X$ has the hereditary approximation property, that is, every closed subspace has the approximation property. In fact, the bounded approximation property passes to each such subspace. To see this when $X$ has a basis, let $P_m$ be its partial sum projections. If $BA=I_Y$ as above, the operators $BP_mA$ on $Y$ have finite rank and satisfy
\[
BP_mAy\to y\quad(y\in Y),\quad
\sup_m\|BP_mA\|\le\|B\|\|A\|\sup_m\|P_m\|.
\]
Johnson and Szankowski \cite[Theorems~2.1 and~3.1]{JS} also constructed a non-Hilbertian Orlicz sequence space with a symmetric basis and the hereditary approximation property.

An earlier result of Casazza and Kalton \cite[Theorem~4.3]{CK} concerns subspaces with an unconditional basis. In their non-Hilbertian Orlicz sequence space $\ell_F$, every unconditional basic sequence is equivalent to a sequence of constant coefficient blocks. Thus every subspace of $\ell_F$ with an unconditional basis is isomorphic to a complemented subspace of $\ell_F$.

We construct a space with a symmetric basis in which the conclusion holds for every closed subspace. Recall that a normalized basis $(u_i)$ is $1$-symmetric if for every finitely supported scalar sequence $(a_i)$, every permutation $\pi$ of $\N$ and all scalars $\theta_i$ of modulus one,
\[
\left\|\sum_i\theta_i a_i u_{\pi(i)}\right\|
=\left\|\sum_i a_i u_i\right\|.
\]
For $1$-unconditionality we require this equality only for $\pi=\operatorname{id}$ and signs $\theta_i=\pm1$. In the complex case the basis we construct admits all changes of phase. The following theorem answers Question~13 in the affirmative.

\begin{theorem}\label{main}
For each $\K\in\{\mathbb R,\mathbb C\}$ there exist a reflexive Orlicz sequence space $X$ over $\K$ and a constant $C_\ast$ with the following properties. The space $X$ has a $1$-symmetric basis and is not isomorphic to a Hilbert space. For every closed subspace $Y$ of $X$ there are bounded linear operators
\[
A\colon Y\to X,\quad B\colon X\to Y
\]
satisfying
\[
BA=I_Y,\quad \|A\|\|B\|\le C_\ast.
\]
\end{theorem}

For the operators in Theorem~\ref{main} we have
\[
(AB)^2=AB,\quad \ran(AB)=A(Y),\quad \|AB\|\le C_\ast.
\]
Thus $AB$ projects onto the copy $A(Y)$, which need not coincide with $Y$. By a theorem of de Rancourt and Kurka \cite{dRK}, every separable non-Hilbertian Orlicz sequence space contains continuum many pairwise non-isomorphic closed subspaces. Applying Theorem~\ref{main} to these subspaces of $X$, we obtain continuum many pairwise non-isomorphic complemented subspaces of $X$, with projection norms at most $C_\ast$.

Cuellar Carrera \cite{CC} proved that every separable space complementably universal for its own subspaces is near Hilbert. This means that it has type $p$ for every $1\le p<2$ and cotype $q$ for every $2<q<\infty$. The Orlicz space constructed by Johnson and Szankowski \cite[Theorem~3.1]{JS} has type~$2$. The space constructed here fails to have type~$2$, as we show in Lemma~\ref{lem:basis}(iii).

\smallskip\noindent\textit{A uniform constant.}
For a space $X$ with a $1$-symmetric basis, the qualitative factorization property already implies a uniform bound. We adapt the direct sum argument of Johnson and Szankowski \cite[Proposition~2]{JS76}. Suppose that there is no common bound. Choose closed subspaces $Y_n$ of $X$ such that
\[
I_{Y_n}=BA,\quad A\colon Y_n\to X,\quad B\colon X\to Y_n
\quad\Longrightarrow\quad \|A\|\|B\|>n.
\]
Choose pairwise disjoint infinite sets $S_n\subset\N$. By symmetry, relabeling the basis along $S_n$ induces an isometry $U_n$ of $X$ onto the coordinate subspace on $S_n$. Put
\[
Y:=\overline{\operatorname{span}}\bigcup_{n\ge1}U_n(Y_n),
\quad Q_n:=P_{S_n}|_Y,
\]
where $P_{S_n}$ is the coordinate projection onto $S_n$. Writing $D_n$ for the change of signs equal to $1$ on $S_n$ and $-1$ elsewhere, we have $P_{S_n}=(I+D_n)/2$. On finite sums we have
\[
Q_n\Big(\sum_k U_ky_k\Big)=U_ny_n\quad(y_k\in Y_k).
\]
By continuity and the closedness of $U_n(Y_n)$, the range of $Q_n$ is $U_n(Y_n)$ and $\|Q_n\|\le1$. Choose $A\colon Y\to X$ and $B\colon X\to Y$ with $BA=I_Y$. Then
\[
A_n:=AU_n|_{Y_n},\quad B_n:=U_n^{-1}Q_nB,\quad
B_nA_n=I_{Y_n},\quad \|A_n\|\|B_n\|\le\|A\|\|B\|.
\]
This contradicts the choice of $Y_n$ for $n>\|A\|\|B\|$. For our space, Corollary~\ref{gamma} identifies the infimum of the uniform bounds in terms of finite-dimensional subspaces.

\smallskip\noindent\textit{Local unconditional structure.}
Theorem~\ref{main} also answers a question about local unconditional structure in the sense of Gordon and Lewis \cite[Section~3]{GL}. We denote by $\chi_u(Y)$ the constant that Komorowski and Tomczak-Jaegermann \cite[Definition~2.1]{KT} write as $\operatorname{lust}(Y)$. This is the infimum of the constants $K\ge1$ for which the inclusion $i_{E,Y}$ of each finite-dimensional subspace $E\subset Y$ admits a factorization
\[
S\colon E\to U,\quad T\colon U\to Y,\quad
TS=i_{E,Y},\quad \|S\|\|T\|\le K,
\]
where $U$ has a $1$-unconditional basis and may depend on $E$. We say that $Y$ has local unconditional structure if $\chi_u(Y)<\infty$. Even when $U$ is finite dimensional, this definition does not require $E\subset U\subset Y$. Acuaviva \cite[Section~1]{Acuaviva} compares this condition with the requirement that each $E$ lie in a finite-dimensional subspace of $Y$ with a basis whose unconditional constant is independent of $E$.

Casazza and Kalton \cite[p.~350]{CK} recorded the conjecture that if all subspaces of a Banach space have local unconditional structure, then the space is isomorphic to a Hilbert space. Androulakis, Casazza and Kutzarova \cite[p.~257]{ACK} distinguished this question from the one in which every subspace is assumed to have an unconditional basis.

For the Rademacher functions $(r_j)$ on $[0,1]$, let
\[
\operatorname{Rad}(X):=\overline{\operatorname{span}}\{r_j x:j\ge1,\ x\in X\}
\subset L_2([0,1],X).
\]
Komorowski and Tomczak-Jaegermann \cite[Corollary~4.5]{KT} proved that $X$ is isomorphic to a Hilbert space if every subspace of $\ell_2(X)$ has local unconditional structure. They proved the same implication with $\operatorname{Rad}(X)$ in place of $\ell_2(X)$. They also recalled the question of whether the same conclusion follows if one assumes only that every subspace of $X$ has local unconditional structure \cite[p.~17]{KT}. The next consequence of Theorem~\ref{main} answers this last question in the negative.

\begin{corollary}\label{gl}
For the space $X$ and the constant $C_\ast$ in Theorem~\ref{main},
\[
\sup\{\chi_u(Y):Y\subset X,\ Y\text{ closed},\ Y\ne\{0\}\}\le C_\ast.
\]
\end{corollary}

\begin{proof}
Fix a nonzero closed subspace $Y$ of $X$ and choose $A,B$ as in Theorem~\ref{main}. For each finite-dimensional subspace $E$ of $Y$,
\[
i_{E,Y}=B(A|_E),\quad \|B\|\|A|_E\|\le C_\ast.
\]
Since the basis of $X$ is $1$-unconditional, it follows that $\chi_u(Y)\le C_\ast$, as in \cite[Lemma~3.2]{GL}.

At the end of Section~\ref{sec:orlicz} we deduce $\chi_u(Y)\le K^2$ directly from Lemma~\ref{lem:finite}(ii), where $K$ is the constant in that lemma. There $U$ is a finite coordinate section of $X$, so the estimate also holds under the finite-dimensional convention of \cite[p.~357]{CK}.
\end{proof}

\smallskip\noindent\textit{Outline of the proof of Theorem~\ref{main}.}
We first factor $I_E$ with a uniform estimate for finite-dimensional $E\subset X$. These factorizations need not agree on overlaps. In the second part of the proof we use an ultrapower to construct a single pair of operators on each closed subspace.

Let $\K$ denote the scalar field and let $|\,\cdot\,|$ denote the Euclidean norm. For $x\in\ell_2$ and an integer $m\ge0$, let
\[
\tau_m(x):=\inf\{|x-v|:\#\operatorname{supp}v\le m\}.
\]
We identify finite lists with sequences by adjoining zeros. We shall choose integers $m_j$ recursively so that
\[
m_0=0,\quad m_1\ge16,\quad m_{j+1}\ge m_j^4\quad(j\ge1).
\]
For these integers we use the quantity
\begin{equation}\label{N}
N(x)^2:=|x|^2+\sum_{j\ge1}2^j\tau_{m_j}(x)^2.
\end{equation}
We put $N(x)=\infty$ for $x\notin\ell_2$. We use only the homogeneity of $N$ and estimates for its individual tails. No triangle inequality for $N$ is assumed. Section~\ref{sec:orlicz} constructs a Luxemburg norm equivalent to $N$.

Why factor the identity through a larger space? Even for a line, the Euclidean orthogonal projection can have arbitrarily large norm on $X$. Denote the coordinate vectors by $\delta_i$. For $l\ge1$ let
\[
n:=2m_l,\quad v:=\frac{1}{\sqrt n}\sum_{i=2}^{n+1}\delta_i,
\quad E:=\operatorname{span}\{\delta_1+v\}.
\]
Let $P_E$ be the Euclidean orthogonal projection onto $E$, extended by zero on the remaining coordinates. Since $|\delta_1+v|^2=2$, we have
\[
P_E\delta_1=\frac{\delta_1+v}{2},\quad N(\delta_1)=1.
\]
Let $D$ delete the first coordinate. Since $|Dx-Dw|\le|x-w|$ and $\#\operatorname{supp}Dw\le\#\operatorname{supp}w$, we have
\[
\tau_m(Dx)\le\tau_m(x)\quad(m\ge0),\quad N(Dx)\le N(x).
\]
Since all nonzero entries of $v$ have the same modulus,
\[
\tau_{m_j}(v)^2=1-\frac{m_j}{n}\ge\frac{1}{2}
\quad(1\le j\le l).
\]
It follows from \eqref{N} that
\[
N(P_E\delta_1)\ge\frac{1}{2} N(v)
\ge\frac{1}{2}\left(1+\frac{1}{2}\sum_{j=1}^l2^j\right)^{\frac{1}{2}}
=2^{\frac{l}{2}-1}.
\]
By \eqref{equiv}, $\|P_E\|_{X\to X}\ge 2^{\frac{l}{2}-1}/\|\delta_1\|_X$. This estimate concerns the Euclidean projections. Every line in $X$ admits a projection of norm one by the Hahn--Banach theorem.

For a subspace $E\subset\K^n$, let $P$ be the Euclidean orthogonal projection onto $E$ and choose $J\ge1$ with $n\le m_J$. We seek a Euclidean coisometry $C_{J+1}$ from a larger coordinate space onto $\K^n$. Thus
\[
C_{J+1}C_{J+1}^*=I,\quad (PC_{J+1})(C_{J+1}^*|_E)=I_E.
\]
We estimate $PC_{J+1}$ directly. Write the input as
\[
z=(z_0,\ldots,z_J),\quad
Z(z)^2:=N(z)^2+\sum_{j=1}^J2^j|z_j|^2,
\]
where $z_0$ lists the scalar coordinates in the initial Euclidean space and $z_j$ for $j\ge1$ lists the coordinates added at step $j$ to complete a contraction to a coisometry. We compute $N(z)$ by applying \eqref{N} to the single list formed by concatenating $z_0,\ldots,z_J$. The extra sum in $Z(z)^2$ accounts for the terms $C|z_j|^2$ in \eqref{syn} when we multiply the successive inequalities by $2^j$ and add them. In Section~\ref{sec:finite} we prove
\[
Z(C_{J+1}^*x)\le C_a N(x)\quad(x\in E),\quad
N(PC_{J+1}z)\le C_s Z(z),
\]
with absolute constants $C_a,C_s$. In Section~\ref{sec:orlicz} we realize $Z$ up to absolute constants in $X$ by replacing each scalar coordinate of $z_j$, $j\ge1$, by a constant block of length $m_j$ with the same Euclidean norm.

We start the recursion with $B_{J+1}:=I-P$. To motivate the choice of $B_j$, put $a=b(t):=2t/(1+2t)$ for $0\le t\le1$. For any $u\in\K$,
\begin{align*}
\min_{v\in\K}\{|u-v|^2+2t|v|^2\}=&a|u|^2,\\
\min_{v\in\K}\{2|u-v|^2+2t|v|^2\}=&\frac{2t}{1+t}|u|^2.
\end{align*}
The first identity suggests $b(B_{j+1})$ as a model for $B_j$. The two minima differ by $a^2|u|^2/(2-a)$. For a fixed smooth unit vector $e$ supported in $(1,2)$ this difference controls, up to a constant, the squared $L_2$ displacement of $ue$ under right translation by $a$. The same translation multiplies the squared norm with weight $\exp(-4s)$ on the half-line by $\exp(-4a)$. These two estimates underlie the two directions of the factorization.

The model operators can send one coordinate vector to a vector supported on all $n$ coordinates. In Section~\ref{sec:step} we replace them by matrices with a uniform bound on the number of nonzero entries in each row and column. We require the estimates only on small supports. The key point in Lemma~\ref{lem:weights} is that one convex combination works in all dimensions for both estimates.

In Section~\ref{sec:finite} we use the support bounds to choose the integers $m_j$ and iterate the estimates. In Section~\ref{sec:orlicz} we construct $X$ and carry out the block representation of $Z$. This completes the finite-dimensional argument.

In Section~\ref{sec:closed} we combine the finite-dimensional factorizations in an ultrapower of $X$, following the argument of Pietsch \cite[Theorem~6.6]{Pietsch}. We allow the coordinate indices to vary along the ultrafilter. A parallelogram argument similar to that of Henson and Raynaud \cite[Proposition~3.1]{HR} shows that the common kernel of these coordinate functionals is a Hilbert space. We use disjoint constant blocks, as in the work of Lindenstrauss and Tzafriri \cite[p.~389]{LTOrlicz}, to represent separable subspaces of this Hilbert component. We then embed the required separable sums in $X$ with distortion arbitrarily close to one and with contractive projections onto their images.

\section{A finite step}\label{sec:step}

We construct the operators that connect two successive stages of the factorization. For a positive operator $Q$ let
\[
Q[x]:=\ip{Qx}{x}.
\]
We take inner products to be linear in the first variable. For a finite-dimensional Hilbert space $H$ we use the identification
\[
\K^n\otimes H=\{y=(y_s)_{s=1}^n:y_s\in H\},\quad
|y|^2=\sum_{s=1}^n|y_s|^2.
\]
We call the index $s$ a site and the corresponding copy of $H$ a fiber. The support in sites and the scalar support, relative to fixed orthonormal bases, are
\[
\operatorname{supp}_{\mathrm{site}} y:=\{s:y_s\ne0\},\quad
\operatorname{supp}y:=\{(s,r):y_s(r)\ne0\}.
\]
For $e\in H$ we use the same symbol for the map $x\mapsto x\otimes e$. Thus
\[
x\mapsto ex:=x\otimes e,\quad e^*y=(\ip{y_s}{e})_{s=1}^n,
\]
so $ee^*$ acts on each fiber separately. In counting entries of a row or column we count only nonzero scalar entries.

In Section~\ref{sec:finite} we shall apply the following lemma to the two factors of the identity. We prove the lemma at the end of this section, after three auxiliary lemmas.

\begin{lemma}\label{step}
For $j\ge1$ let $\varepsilon_j:=2^{-4j}$. There exist finite-dimensional Euclidean spaces $H_j$, unit vectors $e_j\in H_j$ and positive contractions $L_j$ on $H_j$ such that
\[
e_je_j^*\le C L_j
\]
for all $j\ge1$ and the following property holds. For every pair of integers $j,k\ge1$ there exists an integer $M(j,k)$ such that, for every $n$ and every positive contraction $Q$ on $\K^n$, there are a positive contraction $B$ on $\K^n$ and a coisometry
\[
[T\ \ D]\colon(\K^n\otimes H_j)\oplus\K^d\longrightarrow\K^n\otimes H_{j+1},
\quad TT^*+DD^*=I,
\]
with at most $M(j,k)$ nonzero entries in each row and each column of $[T\ \ D]$. The number of added columns $d$ may depend on $j,k,n,Q$. Let
\[
V:=B\otimes L_j,\quad G:=Q\otimes L_{j+1}.
\]
\begin{enumerate}[\upshape(i)]
\item If $x,w\in\K^n$ are each supported on at most $k$ sites, then
\begin{equation}\label{ana}
\begin{split}
&|T^*e_{j+1}x-e_jx|^2+|D^*e_{j+1}x|^2\\
&\quad\le C_0\big(2Q[w]+2|x-w|^2-B[x]\big)
+\varepsilon_j(|x|^2+|w|^2).
\end{split}
\end{equation}
\item Let $y\in\K^n\otimes H_j$ be supported on at most $k$ sites, and let $z\in\K^d$ have at most $k$ nonzero scalar entries. For $u:=Ty+Dz$ we have
\begin{equation}\label{syn}
\begin{split}
&2G[u]+c|Vy|^2+c|e_{j+1}^*u-e_j^*y|^2\\
&\quad\le V[y]+C|z|^2+\varepsilon_j|y|^2.
\end{split}
\end{equation}
\end{enumerate}
The constants $c,C,C_0>0$ are absolute.
\end{lemma}

In \eqref{ana}, the terms in $B$ and $Q$ cancel at consecutive levels after multiplication by $2^j$. In \eqref{syn} the square $|Vy|^2$ will control the error from changing the truncation at the preceding step. This explains why we keep both terms even though the final estimates concern only the two factors.

We first prove two scalar inequalities for translations. To control the supports, we delete the small entries of $Q$ and approximate both functions of the resulting matrix by polynomials. We then choose one convex combination of the approximants for both estimates. Finally, we extend the resulting contraction to a coisometry and estimate the contribution of the new coordinates. Throughout the proof $C$ may vary, but $C_0$ is fixed.

\subsection*{The scalar inequalities}

Fix a smooth real-valued function $e$ supported in $(1,2)$ with $|e|=1$ in $L_2(0,\infty)$. For $a\ge0$ let
\[
(R_a v)(s):=\mathbf{1}_{[a,\infty)}(s)v(s-a),\quad (Lv)(s):=\exp(-4s)v(s),
\]
where $v$ is extended by zero to the negative half-line. For a dyadic mesh size $h_j=2^{-d}$, $d\in\mathbb Z_{\ge0}$, let
\[
H_j:=\operatorname{span}\left\{\mathbf{1}_{[rh_j,(r+1)h_j)}:r\in\mathbb Z,\ 0\le r<\frac{j+3}{h_j}\right\}.
\]
Let $\Pi_j$ denote the orthogonal projection onto $H_j$. We define
\[
L_j:=\Pi_jL|_{H_j},\quad e_j:=\frac{\Pi_je}{|\Pi_je|}.
\]
Here $h_j$ is small enough that $\Pi_je\ne0$.

For $0\le t\le1$ let
\[
a:=b(t)=\frac{2t}{1+2t},\quad U(t):=\Pi_{j+1}R_a|_{H_j},\quad
\eta_j:=\frac{\varepsilon_j}{4}.
\]
Since translations are strongly continuous on $L_2$ and each $H_j$ is finite dimensional, $t\mapsto U(t)$ is continuous in operator norm. Also $\|U(t)\|\le1$. We first need a choice of the mesh sizes that works for all $t$ at every stage.

\begin{lemma}\label{lem:scalar}
There exist dyadic mesh sizes $(h_j)_{j\ge1}$ and absolute constants $C,C_0,\kappa>0$ such that
\[
e_je_j^*\le C L_j\quad(j\ge1)
\]
and the following estimates hold for every $j\ge1$ and $0\le t\le1$.
\begin{enumerate}[\upshape(i)]
\item For the unit vectors $e_j,e_{j+1}$ we have
\begin{equation}\label{sa}
2-2\operatorname{Re}\ip{U(t)e_j}{e_{j+1}}
\le C_0\left(\frac{2t}{1+t}-a\right)+\eta_j.
\end{equation}
\item For every $v\in H_j$ we have
\begin{equation}\label{ss}
\begin{split}
&2tL_{j+1}[U(t)v]+\kappa\big(|aL_jv|^2+|tL_{j+1}U(t)v|^2\big)\\
&\quad{}+\kappa|e_{j+1}^*U(t)v-e_j^*v|^2
\le aL_j[v]+\eta_j|v|^2.
\end{split}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
By averaging over each interval and applying Cauchy--Schwarz to the integral of $e'$, we obtain
\[
|e-\Pi_j e|\le h_j|e'|.
\]
For $h_j|e'|<1$ we therefore have $|\Pi_j e|>0$ and
\[
|e-e_j|\le |e-\Pi_j e|+\big|1-|\Pi_j e|\big|\le 2h_j|e'|.
\]
Since the mesh contains the points $1$ and $2$, the support of $e_j$ lies in $[1,2]$. Hence
\[
|\ip{v}{e_j}|^2\le\int_1^2 |v(s)|^2\,ds\le \exp(8)L_j[v]\quad(v\in H_j).
\]

To prove \eqref{sa}, we extend $e$ by zero to the line. By the fundamental theorem of calculus and translation invariance of the $L_2$ norm,
\[
2-2\operatorname{Re}\ip{R_ae}{e}=|R_ae-e|^2\le a^2|e'|^2.
\]
On the other hand,
\[
\frac{2t}{1+t}-a=\frac{a^2}{2-a}\ge\frac{a^2}{2}.
\]
We may thus take $C_0:=2|e'|^2$. Since $\ip{U(t)e_j}{e_{j+1}}=\ip{R_ae_j}{e_{j+1}}$, the error in replacing $e$ by its two approximations satisfies
\begin{align*}
2\big|\ip{R_ae}{e}-\ip{U(t)e_j}{e_{j+1}}\big|
\le& 2\big(|e-e_j|+|e-e_{j+1}|\big)\\
\le& C(h_j+h_{j+1}).
\end{align*}

For \eqref{ss}, first consider the translation before projecting onto $H_{j+1}$. A change of variable yields
\[
L[R_a v]=\exp(-4a)L_j[v].
\]
By convexity, the endpoint bounds for $-\log(1-a)$ imply $-\log(1-a)\le2a$ throughout $[0,2/3]$. Since $2t=a/(1-a)$, we have
\[
a-2t\exp(-4a)
=a\left(1-\frac{\exp(-4a)}{1-a}\right)
\ge a(1-\exp(-2a))\ge c_1a^2
\]
for some absolute $c_1>0$. Thus both differences, $2t/(1+t)-a$ in \eqref{sa} and $a-2t\exp(-4a)$ here, dominate a positive constant times $a^2$. This allows us to use the same translation in both estimates.

The function $R_a^*e-e$ is supported in $[0,3]$, where $\exp(-4s)\ge\exp(-12)$. Hence Cauchy--Schwarz yields
\[
|\ip{v}{R_a^*e-e}|
\le \exp(6)L_j[v]^{\frac{1}{2}}|R_a^*e-e|
\le C a L_j[v]^{\frac{1}{2}}.
\]
For the last inequality we used $R_a^*e-e=R_a^*(e-R_ae)$ and $|R_ae-e|\le a|e'|$. Since $L_j$ and $L$ are positive contractions and $t\le3a/2$, we also have
\[
|aL_jv|^2+|tLR_av|^2
\le a^2L_j[v]+t^2L[R_a v]\le C a^2L_j[v].
\]
The sum of the three squares is therefore at most $C_1a^2L_j[v]$. We choose $\kappa>0$ so that $\kappa C_1\le c_1$. It follows that
\begin{align*}
&2tL[R_av]+\kappa\big(|aL_jv|^2+|\ip{v}{R_a^*e-e}|^2+|tLR_av|^2\big)\\
&\quad\le \big(2t\exp(-4a)+c_1a^2\big)L_j[v]\le aL_j[v].
\end{align*}

It remains to estimate the error due to the projection. Let $h_{j+1}\le h_j$. The support of $R_av$ lies in $[0,j+4]$, and each interval of the finer mesh contains at most one jump in its interior. Only intervals containing such a jump contribute to the error. Denote the successive values of $v$ by $v_r$ and extend this list by zeros at both ends. Then
\[
|(I-\Pi_{j+1})R_av|^2\le h_{j+1}\sum_r|v_r-v_{r-1}|^2
\le 4\frac{h_{j+1}}{h_j}|v|^2.
\]
Let $\theta_j:=(h_{j+1}/h_j)^{\frac{1}{2}}$ and $w:=U(t)v$. Since $|w-R_av|\le2\theta_j|v|$ and $\|L\|\le1$, we obtain
\[
|L_{j+1}[w]-L[R_av]|\le 4\theta_j|v|^2,\quad
|L_{j+1}w|\le |LR_av|+2\theta_j|v|.
\]
Moreover, $\Pi_{j+1}e_{j+1}=e_{j+1}$ implies
\[
\big|e_{j+1}^*w-e_j^*v-\ip{v}{R_a^*e-e}\big|
\le C(h_j+h_{j+1})|v|.
\]
Each quantity to be squared has modulus at most $2|v|$. Thus the projection and the replacement of $e$ by $e_j,e_{j+1}$ increase the left side by at most $C_2(h_j+h_{j+1}+\theta_j)|v|^2$. We enlarge $C_2$ if necessary to cover the error in \eqref{sa} as well. Starting with a sufficiently small $h_1$, we choose the mesh sizes successively so that
\[
C_2 h_j\le\frac{\eta_j}{3},\quad
C_2 h_{j+1}\le\frac{\eta_{j+1}}{3},\quad C_2\theta_j\le\frac{\eta_j}{3}.
\]
Since $\eta_{j+1}\le\eta_j$, both errors have the required bounds, uniformly in $t$.
\end{proof}

To apply Lemma~\ref{lem:scalar} to a positive contraction $Q$ on $\ell_2$ over a finite or countable set, we use the continuous functional calculus \cite[Theorem~35.7]{Schenker} on each entry of $U=(U_{rs})$. Let
\[
U(Q):=(U_{rs}(Q))_{r,s},\quad V^0:=b(Q)\otimes L_j,\quad G:=Q\otimes L_{j+1}.
\]
The functional calculus preserves products and adjoints, also for matrices of compatible sizes. In particular, if $H(t)$ is a continuous function with values in the positive matrices on $[0,1]$, then $H(Q)\ge0$. Indeed, by uniform polynomial approximation of the square root on a compact interval containing all the spectra, $K(t):=H(t)^{\frac{1}{2}}$ is continuous. Thus
\[
H(t)=K(t)^*K(t)\quad\Rightarrow\quad H(Q)=K(Q)^*K(Q)\ge0.
\]
Applying this observation to the differences between the right and left sides of \eqref{sa} and \eqref{ss} yields the corresponding quadratic form inequalities at $Q$. For the first one we also need a minimum formula. Let $w_0:=(I+Q)^{-1}x$. Completing the square yields
\[
2Q[w]+2|x-w|^2=\ip{2Q(I+Q)^{-1}x}{x}+2(I+Q)[w-w_0].
\]
In particular,
\begin{equation}\label{comp}
\ip{2Q(I+Q)^{-1}x}{x}=\min_w\{2Q[w]+2|x-w|^2\}.
\end{equation}
Using \eqref{comp} in the first of the two quadratic form inequalities at $Q$, we obtain, for all $x,w\in\ell_2$ and $y\in\ell_2\otimes H_j$,
\begin{equation}\label{ideal-a}
\begin{split}
&2|x|^2-2\operatorname{Re}\ip{U(Q)e_jx}{e_{j+1}x}\\
&\quad \le C_0\big(2Q[w]+2|x-w|^2-b(Q)[x]\big)+\eta_j|x|^2
\end{split}
\end{equation}
and
\begin{equation}\label{ideal-s}
\begin{split}
&2G[U(Q)y]+\kappa\big(|V^0y|^2+|GU(Q)y|^2\big)\\
&\quad{}+\kappa|e_{j+1}^*U(Q)y-e_j^*y|^2\le V^0[y]+\eta_j|y|^2.
\end{split}
\end{equation}
We shall use the term $|GU(Q)y|^2$ in \eqref{ideal-s} to estimate a cross term involving $Dz$.

\subsection*{Sparse matrices}

Fix $j\ge1$ and use the meshes from Lemma~\ref{lem:scalar}. We extend $b,U$ from $[0,1]$ to continuous functions on $\mathbb R$ by linear interpolation to zero at $-1$ and $2$ and by zero outside $[-1,2]$. Thus $0\le b\le1$ and $\|U\|\le1$ on $\mathbb R$. For every positive contraction $Q$ on $\K^n$ and integer $i\ge1$ define
\[
(A_i)_{rs}:=Q_{rs}\mathbf{1}_{\{|Q_{rs}|\ge 2^{-i}\}},\quad R:=2^i.
\]
Since $Q$ is a self-adjoint contraction, we have $A_i=A_i^*$ and
\[
\sum_s|Q_{rs}|^2\le1,\quad \#\{s:(A_i)_{rs}\ne0\}\le4^i,\quad \sum_s|(A_i)_{rs}|\le R.
\]
Here the middle bound follows by counting the terms with $|Q_{rs}|^2\ge4^{-i}$, and the last by Cauchy--Schwarz. Applying Cauchy--Schwarz with weights $|(A_i)_{rs}|$ and using the same bound for the column sums, we obtain
\[
|A_i x|^2\le R\sum_{r,s}|(A_i)_{rs}||x_s|^2\le R^2|x|^2.
\]

We approximate $b(A_i)$ and $U(A_i)$ simultaneously. The point is to control the row and column supports even after completing the second approximant to a coisometry.

\begin{lemma}\label{lem:sparse}
For each $i,j\ge1$ there are an odd positive integer $p$ and an integer $d_i\ge1$, both depending only on $i,j$ with the following property. Let $Q$ be any positive contraction on $\K^n$. Let $B_i,T_i$ denote the values at $A_i$ of the degree-$p$ Bernstein polynomials for $b,U$, respectively, on $[-2^i,2^i]$.
\begin{enumerate}[\upshape(i)]
\item The approximants satisfy
\begin{equation}\label{berr}
0\le B_i\le I,\quad \|T_i\|\le1,\quad
\max\{\|B_i-b(A_i)\|,\|T_i-U(A_i)\|\}\le\frac{1}{i}.
\end{equation}
\item There is a matrix $D_i$ with range in $\K^n\otimes H_{j+1}$ such that
\begin{equation}\label{coi}
T_iT_i^*+D_iD_i^*=I.
\end{equation}
\end{enumerate}
Each row and column of $B_i,T_i,D_i$ has at most $d_i$ nonzero entries.
\end{lemma}

\begin{proof}
We use the binomial weights of \cite[formula~(1)]{Bernstein}, rescaled to $[-R,R]$, and choose a common degree $p$ for the two Bernstein polynomials. For $0\le l\le p$ and $t\in[-R,R]$ define
\[
t_l:=R\left(\frac{2l}{p}-1\right),\quad
w_l(t):=\binom{p}{l}\left(\frac{R+t}{2R}\right)^l\left(\frac{R-t}{2R}\right)^{p-l}.
\]
By the binomial formula, $\sum_l w_l(t)=1$. The second central moment is
\[
\sum_l w_l(t)(t_l-t)^2=\frac{R^2-t^2}{p}.
\]
For $f=b$ or $U$ let
\[
\omega_f(\delta):=\sup\{\|f(t)-f(s)\|:s,t\in[-R,R],\ |s-t|\le\delta\}.
\]
We split the sum according to whether $|t_l-t|\le\delta$ or $|t_l-t|>\delta$. Since $\|f\|_\infty\le1$, the moment identity implies
\[
\left\|\sum_l w_l(t)f(t_l)-f(t)\right\|
\le\omega_f(\delta)+\frac{2R^2}{p\delta^2}.
\]
By uniform continuity we may choose $\delta>0$ and then an odd positive integer $p$ such that
\[
\max\{\omega_b(\delta),\omega_U(\delta)\}\le\frac{1}{2i},
\quad p\ge\frac{4iR^2}{\delta^2}.
\]
These choices depend only on $i,j$, and each approximation error is at most $1/(2i)+1/(2i)=1/i$.

Let $A:=A_i/R$ and define
\[
W_l:=w_l(A_i)=\binom{p}{l}\left(\frac{I+A}{2}\right)^l\left(\frac{I-A}{2}\right)^{p-l}.
\]
Then $W_l\ge0$ and $\sum_l W_l=I$. Let
\begin{equation}\label{poly}
B_i:=\sum_l b(t_l)W_l,\quad T_i:=\sum_l W_l\otimes U(t_l),\quad V_i:=B_i\otimes L_j.
\end{equation}
For each eigenvalue of $A_i$ the first two polynomials are convex combinations of the respective values at $t_l$. The choice of $p$ therefore proves \eqref{berr}.

To construct $D_i$, we first factor each $W_l$ as $F_lF_l^*$ while controlling the row and column supports of $F_l$. Write
\[
u:=\left\lfloor\frac{l}{2}\right\rfloor,\quad v:=\left\lfloor\frac{p-l}{2}\right\rfloor,\quad
S_l:=\left(2^{-p}\binom{p}{l}\right)^{\frac{1}{2}}(I+A)^u(I-A)^v.
\]
Since $p$ is odd, exactly one of $l$ and $p-l$ is odd. The factors $I+A$ and $I-A$ commute and are self-adjoint, so
\[
W_l=S_lHS_l^*,\quad
H:=
\begin{cases}
I+A&\text{if $l$ is odd},\\
I-A&\text{if $l$ is even}.
\end{cases}
\]
Since $\sum_s|A_{rs}|\le1$, in both cases we have
\[
H_{rr}\ge1-|A_{rr}|\ge\sum_{s\ne r}|A_{rs}|
=\sum_{s\ne r}|H_{rs}|.
\]
For each $r<s$ with $H_{rs}\ne0$ we take a column supported on $\{r,s\}$ with entries
\[
\frac{H_{rs}}{|H_{rs}|^{\frac{1}{2}}},\quad |H_{rs}|^{\frac{1}{2}}
\]
in rows $r$ and $s$, respectively. The outer product of this column with itself has $(r,s)$ entry $H_{rs}$ and contributes $|H_{rs}|$ to each of the two diagonal entries. To complete the diagonal, for each $r$ we add a column supported at $r$ with entry
\[
\left(H_{rr}-\sum_{s\ne r}|H_{rs}|\right)^{\frac{1}{2}}.
\]
If $K_l$ is the resulting matrix, then
\[
K_lK_l^*=H,\quad F_l:=S_lK_l,\quad F_lF_l^*=W_l.
\]
Each column of $K_l$ has at most two nonzero entries. Each row has at most one more nonzero entry than the corresponding off-diagonal part of $H$. For sums of matrices the bounds on row and column supports add, and for products they multiply. As each row and column of $I\pm A$ contains at most $1+4^i$ nonzero entries, each row and column of $S_l$ contains at most $(1+4^i)^{(p-1)/2}$. The corresponding bound for $K_l$ is $1+4^i$, so for $F_l$ we may take $(1+4^i)^{(p+1)/2}$.

Let $U_l:=U(t_l)$ and $S'_l:=I\otimes U_l$. To form $D_i$, concatenate the following pairs of matrices horizontally for $0\le l\le p$.
\[
F_l\otimes(I-U_lU_l^*)^{\frac{1}{2}},\quad
(S'_l-T_i)(F_l\otimes I_{H_j}).
\]
Summing the contributions of the first matrix in each pair to $D_iD_i^*$ yields
\[
\sum_l W_l\otimes(I-U_lU_l^*)=I-\sum_l W_l\otimes U_lU_l^*.
\]
For the second matrix in each pair, we use \eqref{poly} in the form
\[
\sum_l S'_l(W_l\otimes I_{H_j})=T_i,\quad \sum_l W_l\otimes I_{H_j}=I.
\]
Expanding the products, we obtain
\begin{align*}
&\sum_l(S'_l-T_i)(W_l\otimes I_{H_j})(S'_l-T_i)^*\\
&\quad=\sum_l W_l\otimes U_lU_l^*-T_iT_i^*.
\end{align*}
Adding the two contributions proves \eqref{coi}. The dimensions of $H_j,H_{j+1}$ depend only on $j$. The support bounds for $F_l$, the formulas in \eqref{poly} and the construction of $D_i$ therefore yield a common bound $d_i$ depending only on $j,i$.
\end{proof}

\subsection*{Simultaneous estimates on small supports}

Fix $j,k\ge1$. For each $i$ choose the polynomials and the bound $d_i$ as in Lemma~\ref{lem:sparse}. Recall that $G=Q\otimes L_{j+1}$ and $V_i=B_i\otimes L_j$.

For a set $S$ of sites let $P_S$ be the projection defined by $(P_S v)_r:=\mathbf{1}_S(r)v_r$. We measure the contribution of $GT_i y$ on small sets of sites by
\begin{equation}\label{localnorm}
q_i:=2kd_i,\quad
r_i(y):=\sup_{\#S\le q_i}|P_S G T_i y|.
\end{equation}
Thus $r_i(y)^2$ is the sum of the $q_i$ largest squared fiber norms, or of all of them if $q_i\ge n$. The vector $GT_i y$ itself may have arbitrarily many nonzero fibers.

The restriction to $q_i$ sites serves two purposes. In the proof of Lemma~\ref{step}, $GT_i y$ is paired with a vector supported on at most $2kd_i$ sites. In the compactness argument below, the full norm of $GT_i y$ could lose mass in the limit. For example, consider the unit vectors in $\ell_2$ given by
\[
g_m=\frac{1}{\sqrt2}\left(\delta_1+
      \frac{1}{\sqrt m}\sum_{r=2}^{m+1}\delta_r\right).
\]
The rank-one orthogonal projections $g_m g_m^*$ converge entrywise to $\tfrac12\delta_1\delta_1^*$, yet the distance between their first columns and the limiting first column is always $1/2$. Restricting the number of sites lets us use a uniform bound on the individual coordinates of the tail.

The next lemma provides one convex combination for both estimates in Lemma~\ref{step}. Its weights must be independent of $n$ and $Q$ so that we can choose the support bounds before the dimension and the subspace are known.

\begin{lemma}\label{lem:weights}
With these choices, there exists a finitely supported probability vector $(p_i)$, depending only on $j,k$, such that the following estimates hold for every $n$ and every positive contraction $Q$ on $\K^n$.
\begin{enumerate}[\upshape(i)]
\item For $x,w\in\K^n$ each supported on at most $k$ sites, we have
\begin{equation}\label{ma}
\begin{split}
&\sum_i p_i\big(2|x|^2-2\operatorname{Re}\ip{T_i e_jx}{e_{j+1}x}\big)\\
&\quad \le C_0\Big(2Q[w]+2|x-w|^2-\sum_i p_i B_i[x]\Big)\\
&\hspace{2em}+\varepsilon_j(|x|^2+|w|^2).
\end{split}
\end{equation}
\item For $y\in\K^n\otimes H_j$ supported on at most $k$ sites, we have
\begin{equation}\label{ms}
\begin{split}
&\sum_i p_i\Big(2G[T_i y]+\kappa\big(|V_i y|^2+r_i(y)^2\big)\Big)\\
&\quad{}+\kappa\sum_i p_i |e_{j+1}^*T_i y-e_j^*y|^2\\
&\quad\le\sum_i p_i V_i[y]+\varepsilon_j|y|^2.
\end{split}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
We seek one finite convex combination for both families of tests in all dimensions. For each normalized test we form a sequence of errors. We shall show that the closure of these sequences in the product topology is contained in
\[
c_0(\N):=\{(\xi_i)_{i\ge1}:\xi_i\to0\}.
\]
The coordinate functions on this compact closure are then weakly null. A finite convex combination of them yields the required estimate.

By homogeneity it suffices to consider tests of two kinds, with the respective normalizations
\[
|x|^2+|w|^2=1,\quad |y|=1.
\]
For each test we record the positive part of the error at each $i$, replacing $\varepsilon_j$ by $\eta_j$. With $s_+:=\max\{s,0\}$, for a test of the first kind let
\begin{align*}
\xi_i:=&\Big(2|x|^2-2\operatorname{Re}\ip{T_i e_jx}{e_{j+1}x}\\
&-C_0(2Q[w]+2|x-w|^2-B_i[x])-\eta_j\Big)_+.
\end{align*}
For the second kind let
\begin{align*}
\xi_i:=&\Big(2G[T_i y]+\kappa\big(|V_i y|^2+r_i(y)^2\big)\\
&+\kappa|e_{j+1}^*T_i y-e_j^*y|^2-V_i[y]-\eta_j\Big)_+.
\end{align*}
Since the operators are contractions and $r_i(y)\le|y|$, there is an absolute constant $C_3$ such that $0\le\xi_i\le C_3$. Let $K$ be the closure in $[0,C_3]^{\N}$ of the set of error sequences for tests of both kinds, over all $n$ and $Q$. In the product topology $K$ is compact and metrizable. We claim that
\begin{equation}\label{dec}
\xi_i\to0\quad(\xi\in K).
\end{equation}
Convergence on the original set of tests alone would not suffice. For instance,
\[
(\mathbf 1_{\{i\le m\}})_{i\ge1}\in c_0(\N),\quad
\lim_{m\to\infty}\mathbf 1_{\{i\le m\}}=1\quad(i\ge1).
\]
Thus a product limit of sequences in $c_0(\N)$ can lie outside $c_0(\N)$.

We prove \eqref{dec} in two stages. First we pass to a common diagonal subsequence of the tests indexed by $m$. For each fixed $i$ we identify the limiting error using a test on countably many sites. Only after identifying every coordinate of $\xi$ with this one limiting test do we let $i\to\infty$. In particular, $q_i$ is fixed in the first limit.

\smallskip
\noindent\emph{A common labeling of the sites.}
Fix $\xi\in K$. Choose a sequence of finite-dimensional tests with errors converging coordinatewise to $\xi$. Passing to a subsequence, we may suppose that all tests are of the same kind. We relabel the sites of each matrix $Q^{(m)}$ so that for fixed $i$ the polynomial terms involve only a fixed finite set of sites.

Adjoin countably many zero rows and columns. Mark the sites in the supports of $x^{(m)},w^{(m)}$ or of $y^{(m)}$, as appropriate. Reserve the first $2k$ positions for the marked sites and fill the unused positions with isolated zero sites. At round $l\ge1$, for each site $s$ listed before that round, append all as yet unlisted sites $r$ such that
\[
|Q^{(m)}_{rs}|\ge 2^{-l}.
\]
The column bound allows us to reserve $4^l$ new positions for each such $s$. We fill any unused positions with fresh zero sites. The lengths of the initial list and of the list after round $l$ are therefore
\[
N_0:=2k,\quad N_l:=2k\prod_{a=1}^l(1+4^a)
\]
respectively, independently of $m$. Every entry joining a listed site to an omitted site is zero, since any nonzero entry would eventually exceed the threshold. Thus the coordinate subspace spanned by the listed sites reduces both $Q^{(m)}$ and all its threshold matrices. Polynomials preserve this decomposition. On adjoining zero sites, each scalar polynomial $f$ in \eqref{poly} satisfies
\[
f(A\oplus0)=f(A)\oplus f(0)I,\quad
f(A\oplus0)(v\oplus0)=f(A)v\oplus0,
\]
where $A$ is the original threshold matrix. All test vectors vanish on the added and omitted sites, as do their images under the polynomials in \eqref{poly}. For the second test, $GT_i y$ also vanishes there, so removing these sites from $S$ leaves $|P_SGT_i y|$ unchanged. Thus adding zero sites and discarding omitted sites preserve all test values, including \eqref{localnorm}.

Passing to a diagonal subsequence, we may assume that the marked vectors converge in their common finite-dimensional space and that, for every $r,s,i$, the limits
\[
Q^\infty_{rs}:=\lim_m Q^{(m)}_{rs},\quad
\chi_{i,rs}:=\lim_m\mathbf{1}_{\{|Q^{(m)}_{rs}|\ge 2^{-i}\}}
\]
exist. For each finitely supported vector $v$, we have
\[
0\le\sum_{r,s} Q^\infty_{rs}v_s\overline{v_r}
=\lim_m Q^{(m)}[v]\le|v|^2.
\]
By continuity the form extends to $\ell_2$ and defines a positive contraction $Q_\infty$. Let
\[
(A_i^\infty)_{rs}:=Q^\infty_{rs}\chi_{i,rs}.
\]
Passing to the limit in finite sums shows that $A_i^\infty$ is self-adjoint and that the absolute row and column sums are at most $2^i$. When $|Q^\infty_{rs}|=2^{-i}$, the limiting indicator $\chi_{i,rs}$ may be either zero or one.

\smallskip
\noindent\emph{The limit in $m$ for fixed $i$.}
Let $p$ be the polynomial degree chosen for this $i$ and $j$, and let $A_i^{(m)}$ be the threshold matrix of $Q^{(m)}$. If $v$ is supported on the first $N_{l-1}$ sites and $l\ge i$, round $l$ includes all sites that can occur in the support of $A_i^{(m)}v$. Entrywise convergence on this finite set implies
\[
\operatorname{supp}A_i^{(m)}v\subset\{1,\ldots,N_l\},\quad
|A_i^{(m)}v-A_i^\infty v|\to0.
\]
In particular, for an input supported on the marked sites, the first $N_{i+p-1}$ sites suffice for all powers up to degree $p$. On this common finite set the same conclusion holds for convergent sequences of marked inputs. In \eqref{poly} the degree $p$ is independent of $m$. Let $B_i^\infty,T_i^\infty$ denote the polynomials evaluated at $A_i^\infty$, and let $G_\infty:=Q_\infty\otimes L_{j+1}$. For tests of the first kind let $x:=\lim_m x^{(m)}$ and $w:=\lim_m w^{(m)}$. Then
\[
Q^{(m)}[w^{(m)}]\to Q_\infty[w],\quad B_i^{(m)}[x^{(m)}]\to B_i^\infty[x],
\]
and
\[
T_i^{(m)}e_jx^{(m)}\to T_i^\infty e_jx.
\]
The first limit uses only the marked sites. The other two follow from the support bound for polynomials.

For the second kind, let $G^{(m)}:=Q^{(m)}\otimes L_{j+1}$ and $y:=\lim_m y^{(m)}$. For fixed $i$ we have
\[
v_m:=T_i^{(m)}y^{(m)}\to v:=T_i^\infty y
\]
in norm. All these vectors are supported on a common finite set $S$ of $s$ sites. Entrywise convergence on $S\times S$ implies $G^{(m)}[v_m]\to G_\infty[v]$. The same finite-support argument, applied to the polynomial defining $B_i$, yields
\[
V_i^{(m)}y^{(m)}\to (B_i^\infty\otimes L_j)y
\]
in norm. Thus both terms involving $V_i$ pass to the limit. The only term left to consider is $r_i$.

Choose $l$ so large that $S\subset\{1,\ldots,N_{l-1}\}$. For $r>N_l$ and $a\in S$ we have $|Q^{(m)}_{ra}|<2^{-l}$, so
\[
|(G^{(m)}v_m)_r|
\le 2^{-l}\sum_{a\in S}|L_{j+1}(v_m)_a|
\le 2^{-l}\sqrt{s}\,|v_m|.
\]
The same bound holds for $G_\infty v$. Restricting the supremum in \eqref{localnorm} to subsets of $\{1,\ldots,N_l\}$ changes its value by at most $2^{-l}\sqrt{s q_i}\,|v_m|$, and similarly for $v$. For fixed $l$ the restricted supremum is the maximum of finitely many continuous functions of the entries. Since $|v_m|\le1$, we may let $m\to\infty$ first and then $l\to\infty$ to obtain
\[
r_i^{(m)}(y^{(m)})\to r_i^\infty(y):=\sup_{\#S'\le q_i}|P_{S'}G_\infty T_i^\infty y|.
\]
Thus entrywise convergence on finite sections, together with the uniform coordinate tail estimate supplied by the relabeling, suffices. No estimate uniform in $i$ was needed here.

\smallskip
\noindent\emph{The limit in $i$ on the countable set of sites.}
For the coordinate vector $\delta_s$ at any site $s$,
\[
|(A_i^\infty-Q_\infty)\delta_s|^2
=\sum_r |Q^\infty_{rs}|^2(1-\chi_{i,rs})\to0
\]
by dominated convergence. Indeed, the column $(Q^\infty_{rs})_r$ is square summable, and every nonzero entry eventually exceeds $2^{-i}$ in modulus. Thus $A_i^\infty v\to Q_\infty v$ for every finitely supported $v$. Although $\|A_i^\infty\|$ may grow with $i$, this suffices for strong resolvent convergence and hence for strong convergence of continuous functions vanishing at infinity \cite[Theorem~6.31 and Lemma~6.36]{Teschl}.

We include the argument for the bounded self-adjoint operators used here, passing to the complexification in the real case. For $z\in\mathbb C\setminus\mathbb R$, self-adjointness implies
\[
\|(A_i^\infty-zI)^{-1}\|\le\frac{1}{|\operatorname{Im}z|}.
\]
For finitely supported $v$ we have
\begin{align*}
&\big((A_i^\infty-zI)^{-1}-(Q_\infty-zI)^{-1}\big)(Q_\infty-zI)v\\
&\hspace{2em}=(A_i^\infty-zI)^{-1}(Q_\infty-A_i^\infty)v\to0.
\end{align*}
Since $Q_\infty-zI$ is invertible, the vectors $(Q_\infty-zI)v$ with $v$ finitely supported are dense in $\ell_2$. The uniform resolvent bound therefore extends this convergence to all of $\ell_2$.

Let $C_0(\mathbb R)$ denote the space of continuous functions vanishing at infinity. The algebra generated without constants by $t\mapsto(t-z)^{-1}$, $z\notin\mathbb R$, separates points, is closed under conjugation and vanishes nowhere. By Stone--Weierstrass it is uniformly dense in $C_0(\mathbb R)$. The uniform bounds on the resolvents imply strong convergence of all finite products. For $f\in C_0(\mathbb R)$ and $g$ in this algebra, the functional calculus yields
\[
|(f(A_i^\infty)-f(Q_\infty))v|
\le 2\|f-g\|_\infty |v|+|(g(A_i^\infty)-g(Q_\infty))v|.
\]
It follows by uniform approximation that $f(A_i^\infty)\to f(Q_\infty)$ strongly. For the complexifications of real matrices and real-valued $f$, conjugation commutes with $f(A_i^\infty)$ and $f(Q_\infty)$, so their restrictions preserve the real space. This applies to $b$ and to each real entry of $U$ with respect to bases of real step functions.

The uniform Bernstein estimates \eqref{berr} hold for $A_i^\infty$ as well, since $\|A_i^\infty\|\le2^i$. Applying the preceding conclusion to $b$ and to the finitely many entries of $U$, we obtain
\[
B_i^\infty\to b(Q_\infty),\quad T_i^\infty\to U(Q_\infty)
\quad\text{strongly}.
\]
For each fixed $i$, the preceding passage to the limit in $m$ identifies $\xi_i$ with the error in the limiting test. For tests of the first kind, \eqref{ideal-a} with $Q=Q_\infty$ and $|x|^2\le1$ implies $\xi_i\to0$. For tests of the second kind we use
\[
r_i^\infty(y)\le |G_\infty T_i^\infty y|\to |G_\infty U(Q_\infty)y|.
\]
It follows from \eqref{ideal-s} with $Q=Q_\infty$ that $\limsup_i\xi_i\le0$. Since $\xi_i\ge0$, this proves \eqref{dec}.

\smallskip
\noindent\emph{One convex combination for all tests.}
For each $i$ let $f_i\in C(K,\mathbb R)$ be the coordinate function $f_i(\xi):=\xi_i$. For every finite signed Borel measure $\mu$ on $K$, \eqref{dec} and the bound $0\le f_i\le C_3$ imply
\[
\int_K f_i\,d\mu\to0
\]
by dominated convergence. The dual of $C(K,\mathbb R)$ consists of finite signed regular Borel measures \cite[Theorem~18.1]{Schenker}, so $f_i\to0$ weakly. Thus every continuous linear functional $\varphi$ on $C(K,\mathbb R)$ satisfies
\[
\varphi(0)=\lim_i\varphi(f_i)\le\sup_i\varphi(f_i).
\]
By the characterization of the closed convex hull in \cite[Theorem~22.1]{Schenker}, zero belongs to the norm closure of the convex hull of $\{f_i:i\ge1\}$. We may therefore choose a finitely supported probability vector $(p_i)$ such that
\[
\sup_{\xi\in K}\sum_i p_i\xi_i<\varepsilon_j-\eta_j.
\]
For each test the weighted mean of the signed errors is at most the corresponding mean of their positive parts. Multiplying by $|x|^2+|w|^2$ or $|y|^2$ to undo the normalization proves \eqref{ma} and \eqref{ms} with the same weights for all tests. Both inequalities hold trivially for zero inputs.
\end{proof}

\subsection*{Completion of the coisometry}

\begin{proof}[Proof of Lemma~\ref{step}]
Fix arbitrary $j,k,n,Q$ as in the statement. We use the spaces and operators of Lemma~\ref{lem:scalar}, the matrices of Lemma~\ref{lem:sparse} and the weights of Lemma~\ref{lem:weights}. Restricting the indices to those with $p_i>0$, let
\[
T:=\sum_i p_i T_i,\quad B:=\sum_i p_i B_i,\quad
D:=\big[\sqrt{p_i}D_i\ \ \sqrt{p_i}(T_i-T)\big]_i,
\]
where the brackets denote horizontal concatenation. The convex combination $B$ satisfies $0\le B\le I$. By \eqref{coi},
\begin{align*}
DD^*=&\sum_i p_i(I-T_iT_i^*)+\sum_i p_i(T_i-T)(T_i-T)^*\\
=& I-\sum_i p_i T_iT_i^*+\sum_i p_i T_i T_i^*-TT^*=I-TT^*.
\end{align*}
The support of $(p_i)$ is finite and independent of $n,Q$. The bounds in Lemma~\ref{lem:sparse} therefore yield a common bound $M(j,k)$ on the number of nonzero entries in any row or column of $[T\ \ D]$. Since $e_j,e_{j+1}$ are unit vectors and $TT^*+DD^*=I$,
\[
|T^*e_{j+1}x-e_jx|^2+|D^*e_{j+1}x|^2
=2|x|^2-2\operatorname{Re}\ip{Te_jx}{e_{j+1}x}.
\]
Thus \eqref{ana} follows from \eqref{ma}.

We next turn to \eqref{syn}. In the cross term we write
\[
GTy=GT_i y+G(T-T_i)y.
\]
We use $r_i(y)$ from \eqref{localnorm} for the pairing with the first term and the variance of the convex combination for the second. To do so, decompose $z=(w_i,v_i)_i$ according to the pairs of blocks in $D$ and let
\[
v_i':=v_i-\sqrt{p_i}\sum_l\sqrt{p_l}v_l,\quad
h_i:=D_iw_i+T_iv_i'.
\]
Summing over $i$ yields
\[
Dz=\sum_i\sqrt{p_i}\,h_i.
\]
In the index variable, the map $(v_i)_i\mapsto(v_i')_i$ is the orthogonal projection onto the orthogonal complement of $(\sqrt{p_i})_i$. Since each $[T_i\ \ D_i]$ is a coisometry by \eqref{coi},
\[
\sum_i|h_i|^2\le \sum_i(|w_i|^2+|v_i'|^2)\le |z|^2.
\]
If $z$ has at most $k$ nonzero scalar entries, then $\operatorname{supp}v_i'\subset\bigcup_l\operatorname{supp}v_l$, a set of at most $k$ scalar indices. The column bounds for $T_i,D_i$ imply
\[
\#\operatorname{supp}_{\mathrm{site}}h_i\le2kd_i=q_i.
\]

Let
\[
F:=\sum_i p_i G[(T_i-T)y],\quad R^2:=\sum_i p_i r_i(y)^2,\quad R\ge0.
\]
Since $\#\operatorname{supp}_{\mathrm{site}}h_i\le q_i$, we may take $S=\operatorname{supp}_{\mathrm{site}}h_i$ in \eqref{localnorm}. Using also $G^2\le G$, we obtain
\[
|\ip{GT_i y}{h_i}|\le r_i(y)|h_i|,\quad
|G(T-T_i)y|^2\le G[(T_i-T)y].
\]
It follows that
\begin{align*}
|\ip{GTy}{Dz}|
\le&\sum_i\sqrt{p_i}\big(r_i(y)+G[(T_i-T)y]^{\frac{1}{2}}\big)|h_i|\\
\le&(R+\sqrt F)|z|,
\end{align*}
where the last inequality follows from Cauchy--Schwarz in the index $i$. Expanding the quadratic forms in $F$, we find that
\[
G[Ty]=\sum_i p_i G[T_i y]-F.
\]
Since $G[Dz]\le|z|^2$, we obtain
\begin{align*}
2G[Ty+Dz]\le& 2\sum_i p_iG[T_i y]-2F+4(R+\sqrt F)|z|+2|z|^2\\
\le&2\sum_i p_iG[T_i y]+\kappa R^2+C|z|^2.
\end{align*}
In the last step we used
\[
4R|z|\le \kappa R^2+\frac{4|z|^2}{\kappa},\quad
4\sqrt F|z|\le2F+2|z|^2.
\]

For $u:=Ty+Dz$ and $V=B\otimes L_j$, convexity of the squared norm yields
\[
|Vy|^2\le\sum_i p_i|V_i y|^2
\]
and
\[
|e_{j+1}^*u-e_j^*y|^2
\le2\sum_i p_i|e_{j+1}^*T_i y-e_j^*y|^2+2|z|^2.
\]
In the second inequality we used $|e_{j+1}^*Dz|\le |z|$. Combining the preceding estimates with \eqref{ms} and using $V[y]=\sum_i p_iV_i[y]$, we obtain \eqref{syn} with $c:=\kappa/2$.
\end{proof}

\section{Uniform estimates in finite dimensions}\label{sec:finite}

We now iterate Lemma~\ref{step}. Its support bounds determine how fast the integers in \eqref{N} must grow. Choose $m_1\ge16$. Once $m_j$ is fixed, let
\[
M_j:=\max\{2,M(j,m_j)\},
\]
using the larger of the bounds for the two scalar fields. We choose $m_{j+1}$ so that
\begin{equation}\label{growth}
m_{j+1}\ge \max\left\{m_j^4,\ m_j(1+\dim H_{j+1})\prod_{l=1}^j M_l\right\}.
\end{equation}
Since the spaces $H_j$ are already fixed, these choices are independent of the dimension and of the subspace to which we shall apply the estimates.

Fix an arbitrary subspace $E\subset\K^n$. Let $P$ be the Euclidean orthogonal projection onto $E$, and choose $J\ge1$ with $m_J\ge n$. Starting with $B_{J+1}:=I-P$, we apply Lemma~\ref{step} in descending order for $j=J,\ldots,1$ with
\[
Q:=B_{j+1},\quad k:=m_j.
\]
Denote the resulting matrices by $B_j,T_j,D_j$ and let
\[
V_j:=B_j\otimes L_j\quad(1\le j\le J+1).
\]
At step $j$ the operators $V,G$ of the lemma are $V_j,V_{j+1}$, respectively. Each $B_j$ is a positive contraction, as required for the next application.

For $1\le j\le J$ let $\mathcal Z_j$ be the domain of $D_j$, and let
\[
\mathcal Z_0:=\K^n\otimes H_1,\quad
\mathcal Z:=\bigoplus_{j=0}^J\mathcal Z_j,\quad |z|^2:=\sum_{j=0}^J|z_j|^2.
\]
We regard $z=(z_0,\ldots,z_J)\in\mathcal Z$ as a single list of scalars. For $1\le j\le J+1$ we define
\[
R_j\colon\mathcal Z\to\K^n\otimes H_j,\quad
C_j\colon\mathcal Z\to\K^n
\]
by the recursion
\begin{equation}\label{states}
\begin{split}
R_1z:=&z_0,\quad R_{j+1}z:=T_jR_jz+D_jz_j\quad(1\le j\le J),\\
C_j:=&e_j^*R_j\quad(1\le j\le J+1).
\end{split}
\end{equation}
The vector $R_jz$ depends only on $z_0,\ldots,z_{j-1}$. Starting with $R_1R_1^*=I$, we therefore obtain by induction
\[
R_{j+1}R_{j+1}^*=T_j R_jR_j^*T_j^*+D_jD_j^*=I.
\]
It follows that
\[
C_jC_j^*=e_j^*R_jR_j^*e_j=I,\quad PC_{J+1}C_{J+1}^*|_E=I_E.
\]
All adjoints here are Euclidean. We first construct the matrices for the given $E$ and then compute the successive vectors for the given $z$, in the following order.
\[
\begin{gathered}
B_{J+1}=I-P\ \longrightarrow\ B_J\ \longrightarrow\ \cdots\ \longrightarrow\ B_1,\\
R_1z=z_0\ \longrightarrow\ R_2z\ \longrightarrow\ \cdots\ \longrightarrow\ R_{J+1}z.
\end{gathered}
\]
Recall that we measure the input by
\begin{equation}\label{weighted}
Z(z)^2:=N(z)^2+\sum_{j=1}^J2^j|z_j|^2.
\end{equation}
We shall prove the two estimates
\begin{equation}\label{fin}
Z(C_{J+1}^*x)\le C_a N(x)\quad(x\in E),\quad
N(PC_{J+1}z)\le C_s Z(z)\quad(z\in\mathcal Z).
\end{equation}

We use a weighted Hardy inequality. For vectors $a,a_1,\ldots,a_{J+1}$ in a common Euclidean space, we have
\begin{equation}\label{hardy}
\sum_{j=1}^J2^j|a-a_j|^2\le C\left(2^J|a-a_{J+1}|^2+\sum_{j=1}^J2^j|a_{j+1}-a_j|^2\right).
\end{equation}
Indeed, let $b_j:=2^{j/2}|a_{j+1}-a_j|$ for $1\le j\le J$ and $b_j:=0$ for $j>J$. Adding successive differences, we obtain
\[
2^{\frac{j}{2}}|a-a_j|\le 2^{\frac{j}{2}}|a-a_{J+1}|+\sum_{l\ge0}2^{-\frac{l}{2}}b_{j+l}.
\]
Taking the $\ell_2$ norm in $j$ and applying the triangle inequality, we obtain
\[
\left(\sum_{j=1}^J 2^j|a-a_j|^2\right)^{\frac{1}{2}}
\le 2^{\frac{J+1}{2}}|a-a_{J+1}|+
\sum_{l\ge0}2^{-\frac{l}{2}}\|b\|_2.
\]
The geometric series converges, so squaring proves \eqref{hardy}.

We also need bounds on the supports in \eqref{states}. At step $l$ the map
\[
(u,z_l,\ldots,z_J)\mapsto(T_lu+D_lz_l,z_{l+1},\ldots,z_J)
\]
has at most $M_l$ nonzero entries in each row and column. Write $d(S)$ for the largest number of nonzero scalar entries in any row or column of $S$. Since $d(ST)\le d(S)d(T)$ and $d(S^*)=d(S)$,
\[
d(R_j)\le\prod_{l<j}M_l,\quad
d(C_j)=d(C_j^*)\le(\dim H_j)\prod_{l<j}M_l.
\]
For $2\le j\le J+1$, \eqref{growth} implies
\[
m_{j-1}(1+\dim H_j)\prod_{l<j}M_l\le m_j.
\]
Consequently,
\begin{equation}\label{counts}
\begin{split}
\#\operatorname{supp}z\le m_{j-1}\ \Rightarrow&
\ \max\{\#\operatorname{supp}_{\mathrm{site}}R_jz,\#\operatorname{supp}C_jz\}\le m_j,\\
\#\operatorname{supp}x\le m_{j-1}\ \Rightarrow&
\ \#\operatorname{supp}C_j^*x\le m_j.
\end{split}
\end{equation}
For $j=1$ both implications hold because $m_0=0$.

The shift from $m_{j-1}$ to $m_j$ in \eqref{counts} costs a factor of two in the weighted sums. Indeed, for any finite list $v$ we have
\begin{equation}\label{shift}
\sum_{j=1}^J2^j\tau_{m_{j-1}}(v)^2
=2\left(|v|^2+\sum_{s=1}^{J-1}2^s\tau_{m_s}(v)^2\right)
\le2N(v)^2.
\end{equation}

\subsection*{Analysis}

We first use \eqref{ana} to estimate $C_{J+1}^*$ on $E$.

\begin{lemma}\label{lem:analysis}
Let $E,P,J$ and the maps in \eqref{states} be as above. With $Z$ as in \eqref{weighted}, we have
\[
Z(C_{J+1}^*x)\le C_a N(x)\quad(x\in E)
\]
for an absolute constant $C_a$.
\end{lemma}

\begin{proof}
Fix an arbitrary $x\in E$. Let $x_j$ be the truncation of $x$ to the $\min\{m_{j-1},n\}$ coordinates of largest modulus. We break ties in a fixed order. Then $x_1=0$, $x_{J+1}=x$ and
\begin{equation}\label{xtails}
\begin{split}
\sum_{j=1}^J2^j|x_{j+1}-x_j|^2\le&\sum_{j=1}^J2^j|x-x_j|^2\\
=&\sum_{j=1}^J2^j\tau_{m_{j-1}}(x)^2\le2N(x)^2.
\end{split}
\end{equation}
The first inequality follows from the nesting of the retained sets. The last follows from \eqref{shift} with $v=x$.

Let $\Delta_j:=C_{j+1}^*-C_j^*$, and let $\iota_j\colon\mathcal Z_j\to\mathcal Z$ denote the coordinate inclusion. By \eqref{states},
\[
\Delta_jx_j=R_j^*(T_j^*e_{j+1}x_j-e_jx_j)+\iota_jD_j^*e_{j+1}x_j.
\]
The summands are orthogonal and both $R_j^*$ and $\iota_j$ are isometries. Each of $x_j,x_{j+1}$ is supported on at most $m_j$ sites. Applying \eqref{ana} with $(x,w)=(x_j,x_{j+1})$ yields
\begin{align*}
|\Delta_jx_j|^2
=&|T_j^*e_{j+1}x_j-e_jx_j|^2+|D_j^*e_{j+1}x_j|^2\\
\le& C_0\big(2B_{j+1}[x_{j+1}]-B_j[x_j]+2|x_j-x_{j+1}|^2\big)\\
&{}+2\varepsilon_j|x|^2.
\end{align*}
We multiply by $2^j$ and sum over $j$. The intermediate terms involving $B_j$ cancel in pairs. Since $x\in E$, we have
\[
\sum_{j=1}^J2^j(2B_{j+1}[x_{j+1}]-B_j[x_j])
=2^{J+1}(I-P)[x]-2B_1[0]=0.
\]
By \eqref{xtails} and the summability of $2^j\varepsilon_j$,
\[
\sum_{j=1}^J2^j|\Delta_jx_j|^2\le C N(x)^2.
\]
Using $\|\Delta_j\|\le2$ to replace $x_j$ by $x$, we obtain
\begin{align*}
\sum_{j=1}^J2^j|\Delta_jx|^2
\le&2\sum_{j=1}^J2^j|\Delta_jx_j|^2+8\sum_{j=1}^J2^j|x-x_j|^2\\
\le&C N(x)^2.
\end{align*}
Applying \eqref{hardy} with $a:=C_{J+1}^*x$ and $a_j:=C_j^*x$, we have $a=a_{J+1}$ and
\[
\sum_{j=1}^J2^j|a-a_j|^2\le C\sum_{j=1}^J2^j|\Delta_jx|^2\le C N(x)^2.
\]
Combining this with \eqref{xtails} and using the isometries $C_j^*$, we obtain
\begin{align*}
\sum_{j=1}^J2^j|C_{J+1}^*x-C_j^*x_j|^2
\le&2\sum_{j=1}^J2^j\big(|a-a_j|^2+|x-x_j|^2\big)\\
\le&C N(x)^2.
\end{align*}

Let $v:=C_{J+1}^*x$. By \eqref{counts}, $C_j^*x_j$ has at most $m_j$ nonzero scalar entries. These all lie in the first $j$ summands $\mathcal Z_0,\ldots,\mathcal Z_{j-1}$. Thus
\[
\tau_{m_j}(v)^2+|v_j|^2\le 2|v-C_j^*x_j|^2\quad(1\le j\le J).
\]
For $j=J+1$ we may apply \eqref{counts} to $x$ itself, since
\[
\#\operatorname{supp}x\le n\le m_J
\quad\Longrightarrow\quad
\#\operatorname{supp}C_{J+1}^*x\le m_{J+1}.
\]
Thus $\tau_{m_j}(v)=0$ for $j>J$. Since $|v|=|x|$, it follows from \eqref{weighted} that
\[
Z(v)^2\le |x|^2+2\sum_{j=1}^J2^j|v-C_j^*x_j|^2\le C N(x)^2.\qedhere
\]
\end{proof}

\subsection*{Synthesis}

For the second estimate we apply \eqref{syn} to successive truncations of the input, including the truncation at $j=J$. Only in forming the final state do we restore the entire input.

\begin{lemma}\label{lem:synthesis}
With the same choices as in Lemma~\ref{lem:analysis}, we have
\[
N(PC_{J+1}z)\le C_s Z(z)\quad(z\in\mathcal Z)
\]
for an absolute constant $C_s$.
\end{lemma}

\begin{proof}
Fix an arbitrary $z\in\mathcal Z$. For $1\le j\le J$ let $z^{(j)}$ be the truncation of the entire list of scalars to the $m_{j-1}$ entries of largest modulus, retaining all entries if there are fewer. Again we break ties in a fixed order so that the retained sets are nested. Since $\dim\mathcal Z$ may exceed $m_J$, we take $z^{(J+1)}:=z$ without truncation. Define
\[
u_j:=R_jz^{(j)},\quad a_j:=e_j^*u_j\quad(1\le j\le J+1)
\]
and
\[
\widehat u_{j+1}:=R_{j+1}z^{(j)},\quad
\delta_{j+1}:=u_{j+1}-\widehat u_{j+1}\quad(1\le j\le J).
\]
By the contractivity of $R_{j+1}$, the nesting of the retained sets and \eqref{shift} with $v=z$, we have
\[
|\delta_{j+1}|\le|z^{(j+1)}-z^{(j)}|\le\tau_{m_{j-1}}(z),\quad
\sum_{j=1}^J2^j|\delta_{j+1}|^2\le2N(z)^2.
\]

For $1\le j\le J$, \eqref{counts} shows that $u_j$ is supported on at most $m_j$ sites. The component $(z^{(j)})_j$ has at most $m_{j-1}$ nonzero scalar entries. By \eqref{states}, the image of the pair $(u_j,(z^{(j)})_j)$ is
\[
T_ju_j+D_j(z^{(j)})_j=R_{j+1}z^{(j)}=\widehat u_{j+1}.
\]
\smallskip
\noindent\emph{The last truncation.}
In Lemma~\ref{lem:analysis} we had $\#\operatorname{supp}x\le n\le m_J$. Here $\#\operatorname{supp}z$ may exceed $m_J$. Since $\#\operatorname{supp}z^{(J)}\le m_{J-1}$, at $j=J$ we apply \eqref{syn} only to $u_J=R_Jz^{(J)}$ and $(z^{(J)})_J$. We then restore the full input by writing
\[
u_{J+1}=\widehat u_{J+1}+\delta_{J+1},\quad
2^J|\delta_{J+1}|^2\le2^J\tau_{m_{J-1}}(z)^2\le2N(z)^2.
\]
For each $1\le j\le J$, we apply \eqref{syn} with $y=u_j$ and with $(z^{(j)})_j$ as the added coordinates. Since $|u_j|\le|z|$ and $|(z^{(j)})_j|\le|z_j|$, we obtain
\begin{align*}
&2V_{j+1}[\widehat u_{j+1}]+c|V_j u_j|^2+c|e_{j+1}^*\widehat u_{j+1}-a_j|^2\\
&\quad \le V_j[u_j]+C|z_j|^2+\varepsilon_j |z|^2.
\end{align*}
To replace $\widehat u_{j+1}$ by $u_{j+1}$ we use the identity $\widehat u_{j+1}=u_{j+1}-\delta_{j+1}$. Positivity and Cauchy--Schwarz yield
\begin{align*}
&V_{j+1}[u_{j+1}]-V_{j+1}[\widehat u_{j+1}]\\
&\quad =2\operatorname{Re}\ip{V_{j+1}u_{j+1}}{\delta_{j+1}}-V_{j+1}[\delta_{j+1}]\\
&\quad \le2|V_{j+1}u_{j+1}|\,|\delta_{j+1}|.
\end{align*}
Since $a_{j+1}=e_{j+1}^*u_{j+1}$ and $\|e_{j+1}^*\|=1$, we have
\[
\frac{1}{2}|a_{j+1}-a_j|^2\le |e_{j+1}^*\widehat u_{j+1}-a_j|^2+|\delta_{j+1}|^2.
\]
For $\lambda>0$ we use $4rs\le\lambda r^2+4s^2/\lambda$ with $r=|V_{j+1}u_{j+1}|$ and $s=|\delta_{j+1}|$. Combining the preceding inequalities, we obtain
\begin{align*}
&2V_{j+1}[u_{j+1}]+c|V_ju_j|^2+\frac{c}{2}|a_{j+1}-a_j|^2\\
&\quad\le V_j[u_j]+\lambda |V_{j+1}u_{j+1}|^2\\
&\hspace{2em}{}+C_\lambda(|\delta_{j+1}|^2+|z_j|^2)+\varepsilon_j|z|^2.
\end{align*}
We multiply by $2^j$ and sum over $1\le j\le J$. Since $u_1=0$,
\[
\sum_{j=1}^J2^j\big(2V_{j+1}[u_{j+1}]-V_j[u_j]\big)
=2^{J+1}V_{J+1}[u_{J+1}].
\]
To absorb the term with coefficient $\lambda$, we shift the index and use $V_{J+1}^2\le V_{J+1}$. Thus
\[
\sum_{j=1}^J2^j|V_{j+1}u_{j+1}|^2
\le\frac{1}{2}\sum_{j=2}^J2^j|V_j u_j|^2+2^JV_{J+1}[u_{J+1}],
\]
where the factor $1/2$ comes from the shift of index. After absorption the coefficient of $2^JV_{J+1}[u_{J+1}]$ is at least $2-\lambda$, and the coefficient of $2^j|V_ju_j|^2$ is at least $c-\lambda/2$ for $2\le j\le J$. Taking $\lambda:=\min\{c,1\}/2$ makes both coefficients positive. By the bound on the $\delta_{j+1}$, the summability of $2^j\varepsilon_j$ and \eqref{weighted},
\[
2^JV_{J+1}[u_{J+1}]+\sum_{j=1}^J2^j|a_{j+1}-a_j|^2\le C Z(z)^2.
\]

Let $a:=Pa_{J+1}=PC_{J+1}z$. Since $I-P$ is an orthogonal projection, the bound $e_{J+1}e_{J+1}^*\le C L_{J+1}$ in Lemma~\ref{step} implies
\[
|a-a_{J+1}|^2
=\big((I-P)\otimes e_{J+1}e_{J+1}^*\big)[u_{J+1}]
\le C V_{J+1}[u_{J+1}].
\]
Here $e_{J+1}e_{J+1}^*$ in the tensor product acts on $H_{J+1}$. For $j\le J$, $a_j=C_jz^{(j)}$ and \eqref{counts} imply $\tau_{m_j}(a)\le |a-a_j|$. For $j>J$ the tails vanish since $n\le m_J$. Applying \eqref{hardy} to $a,a_1,\ldots,a_{J+1}$ and using $|a|\le|z|$, we conclude that
\[
N(a)^2\le |z|^2+\sum_{j=1}^J2^j|a-a_j|^2\le C Z(z)^2.\qedhere
\]
\end{proof}

Combining Lemmas~\ref{lem:analysis} and~\ref{lem:synthesis}, we obtain \eqref{fin} with absolute constants $C_a,C_s$ independent of the support bounds. Since $PC_{J+1}C_{J+1}^*|_E=I_E$, it remains to represent both $N$ and $Z$, up to absolute constants, by norms in the same Banach space.

\section{The Orlicz sequence space}\label{sec:orlicz}

We first construct an Orlicz function whose Luxemburg norm is equivalent to $N$. After establishing the properties of the basis and proving reflexivity, we use disjoint constant blocks to realize $Z$ and apply \eqref{fin}.

\subsection*{Choice of Orlicz function}

To detect $\tau_{m_j}$ we use a convex function which agrees with $t^2$ up to a cutoff $d\ge m_j^{-1/2}$ and is linear thereafter. We average over a logarithmic interval of cutoffs. In this construction we need only $m_1\ge16$ and $m_{j+1}\ge m_j^4$. Let
\[
\ell_j:=\frac{1}{2}\log m_j,\quad I_j:=\left[\frac{\ell_j}{2},\ell_j\right].
\]
For $t\ge0$ and $d>0$ define
\[
\psi_d(t):=
\begin{cases}
t^2&0\le t\le d,\\
2dt-d^2&t>d,
\end{cases}
\]
and let
\[
M(t):=t^2+\sum_{j\ge1}\frac{2^j}{|I_j|}\int_{I_j}\psi_{\exp(-s)}(t)\,ds.
\]
To study $M$ near zero, we use the ratio
\[
\alpha(u):=\exp(2u)M(\exp(-u))\quad(u\in\mathbb R).
\]
The quadratic part of each $\psi_d$ yields the lower bound in \eqref{equiv}. In Section~\ref{sec:closed}, the divergence of $\alpha(u)$ as $u\to\infty$ forces the Euclidean norms of representatives of the Hilbert component to tend to zero along the ultrafilter. The Lipschitz estimate for $\alpha$ controls both the error in the parallelogram identity and the distortion of the block embedding.

For each scalar sequence $x$ we define the modular $\rho$ and the corresponding Orlicz sequence space by
\[
\rho(x):=\sum_i M(|x_i|),\quad X:=\ell_M:=\{x:\rho\left(\frac{x}{\lambda}\right)\le1\text{ for some }\lambda>0\}.
\]
For $x\in X$ we define the Luxemburg functional by
\begin{equation}\label{lux}
\|x\|_X:=\inf\{\lambda>0:\rho\left(\frac{x}{\lambda}\right)\le1\}.
\end{equation}
The next lemma relates the Luxemburg functional to the approximation errors in \eqref{N}.

\begin{lemma}\label{lem:orlicz}
Suppose $m_1\ge16$ and $m_{j+1}\ge m_j^4$ for every $j\ge1$.
\begin{enumerate}[\upshape(i)]
\item The function $M$ is continuous, strictly increasing and convex, with $M(0)=0$ and $M(t)\ge t^2$. The function $\alpha$ satisfies
\[
0\le \alpha(u+h)-\alpha(u)\le Ch\quad(u\in\mathbb R,\ h\ge0),\quad
\lim_{u\to\infty}\alpha(u)=\infty.
\]
\item For $t\ge0$ and $0<a\le1$ we have
\begin{equation}\label{scale}
\begin{split}
M(2t)\le&4M(t),\\
a^2M(t)\le M(at)\le&a^2(1+C\log\frac{1}{a})M(t)\le C'a^{\frac{3}{2}}M(t).
\end{split}
\end{equation}
\item With the Luxemburg norm \eqref{lux}, $X$ is a Banach space. Moreover,
\[
X=\{x\in\ell_2:N(x)<\infty\},
\]
and for every $x\in X$ we have
\begin{equation}\label{equiv}
N(x)\le\|x\|_X\le C_M N(x).
\end{equation}
\end{enumerate}
All constants are absolute.
\end{lemma}

\begin{proof}
The inequality $\psi_d(t)\le2dt$ implies
\[
0\le\frac{2^j}{|I_j|}\int_{I_j}\psi_{\exp(-s)}(t)\,ds
\le 2^{j+1}t\exp\left(-\frac{\ell_j}{2}\right).
\]
Since $\ell_{j+1}\ge4\ell_j$, the series converges locally uniformly. Each $\psi_d$ is increasing and convex, with matching derivatives at $d$. The term $t^2$ ensures strict increase. Thus $M$ is continuous, strictly increasing and convex, with $M(0)=0$ and $M(t)\ge t^2$.

Substituting $t=\exp(-u)$ into the definition of $M$, we obtain
\begin{equation}\label{ratio}
M(t)=t^2 \alpha\left(\log\frac{1}{t}\right)\quad(t>0),\quad
\alpha(u)=1+\int_{\mathbb R}f(s)g(u-s)\,ds,
\end{equation}
where
\[
f:=\sum_{j\ge1}\frac{2^j}{|I_j|}\mathbf{1}_{I_j},\quad
g(v):=
\begin{cases}
1&v\ge0,\\
2\exp(v)-\exp(2v)&v<0.
\end{cases}
\]
Indeed, $\psi_{\exp(-s)}(\exp(-u))=\exp(-2u)g(u-s)$. The intervals $I_j$ are disjoint and $\ell_j\ge4^{j-1}\ell_1$ with $\ell_1\ge\log4$. Hence
\[
\|f\|_\infty=\sup_{j\ge1}\frac{2^{j+1}}{\ell_j}\le C.
\]
Since $g$ increases from zero to one, $g'\ge0$ and $\int_{\mathbb R}g'=1$. For $h\ge0$, integrating the translates of $g'$ yields
\begin{equation}\label{lip}
0\le \alpha(u+h)-\alpha(u)
\le\|f\|_\infty\int_{\mathbb R}\int_0^h g'(v+r)\,dr\,dv\le Ch.
\end{equation}
For $s\in I_l$ with $l\le j$ we have $g(\ell_j-s)=1$. Consequently,
\[
\alpha(\ell_j)\ge1+\sum_{l=1}^j 2^l\quad\Rightarrow\quad\lim_{u\to\infty}\alpha(u)=\infty,
\]
where we used monotonicity in the last step. By \eqref{ratio}, the same monotonicity implies $M(2t)\le4M(t)$. For $0<a\le1$ and $t>0$, \eqref{lip} yields
\[
0\le M(at)-a^2M(t)\le Ca^2t^2\log\frac{1}{a}\le Ca^2 M(t)\log\frac{1}{a}.
\]
Since $\sup_{0<a\le1}a^{\frac{1}{2}}\log(1/a)<\infty$, we obtain \eqref{scale}.

We next verify that \eqref{lux} defines a Banach norm. The set $\{\rho\le1\}$ is convex, balanced and contained in the Euclidean unit ball. Its gauge is a norm on $X$, invariant under permutations and coordinatewise changes of phase. Coordinate projections are contractions.

To prove completeness, let $(x^{(r)})$ be Cauchy in $X$. Since $|x|\le\|x\|_X$, the sequence has a coordinatewise limit $x$. For $\delta>0$ and all sufficiently large $r,s$ we have $\|x^{(r)}-x^{(s)}\|_X<\delta$. Fatou's lemma yields
\[
\rho\left(\frac{x^{(r)}-x}{\delta}\right)\le\liminf_s\rho\left(\frac{x^{(r)}-x^{(s)}}{\delta}\right)\le1.
\]
Thus $x\in X$ and $\|x^{(r)}-x\|_X\to0$.

To prove the lower bound in \eqref{equiv}, suppose $\rho(x)\le1$. Then $|x|\le1$. After we remove the $m_j$ largest coordinates in modulus, the remaining coordinates satisfy $|x_i|\le m_j^{-1/2}\le\exp(-s)$ for $s\in I_j$. Thus
\[
\sum_i\psi_{\exp(-s)}(|x_i|)\ge\tau_{m_j}(x)^2\quad(s\in I_j).
\]
Integrating over $I_j$ and summing with the weights in $M$, we obtain
\[
N(x)^2\le\rho(x)\le1.
\]
Applying this to $x/\lambda$ in \eqref{lux} proves the first inequality.

Conversely, suppose $N(x)=1$ and arrange the moduli in nonincreasing order. We omit zeros if infinitely many entries are nonzero and append zeros if only finitely many are nonzero. For $j>1$ and $s\in I_j$ we have $\exp(-s)\le m_j^{-1/4}$. Using $\psi_d(t)\le2dt$, Cauchy--Schwarz and $m_j\ge m_{j-1}^4$, we obtain
\[
\sum_{i\le m_{j-1}}\psi_{\exp(-s)}(|x_i|)
\le 2m_j^{-\frac{1}{4}}\sqrt{m_{j-1}}\,|x|\le 2m_{j-1}^{-\frac{1}{2}}.
\]
Since $\psi_d(t)\le t^2$, the remaining terms satisfy
\[
\sum_{i>m_{j-1}}\psi_{\exp(-s)}(|x_i|)\le\tau_{m_{j-1}}(x)^2.
\]
For $j=1$ the full sum is at most $|x|^2\le1$. Integrating and shifting the index in the tail sum, we obtain
\[
\rho(x)\le 3+2\sum_{j\ge1}2^j\tau_{m_j}(x)^2+2\sum_{j>1}2^j m_{j-1}^{-\frac{1}{2}}\le C.
\]
The last series converges since $m_j\ge16^{4^{j-1}}$. For $C\ge1$, convexity yields $\rho(x/C)\le\rho(x)/C\le1$. Homogeneity proves \eqref{equiv} for all $x$ with $N(x)<\infty$. All interchanges of sums and integrals above involve nonnegative terms, so the argument applies to infinite sequences as well.
\end{proof}

\subsection*{The basis and reflexivity}

Let $\delta_i$ be the $i$th coordinate vector and $P_n$ the projection onto the first $n$ coordinates. We shall use norm convergence of the truncations and reflexivity to pass to closed subspaces.

\begin{lemma}\label{lem:basis}
Let $X$ be the space in Lemma~\ref{lem:orlicz}.
\begin{enumerate}[\upshape(i)]
\item The normalized coordinate vectors
\[
\big(M^{-1}(1)\delta_i\big)_{i\ge1}
\]
form a $1$-symmetric basis of $X$.
\item The space $X$ is reflexive.
\item The space $X$ fails to have type $2$. In particular, it is not isomorphic to a Hilbert space.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix $x\in X$ and $\delta>0$. Choose $\lambda>0$ with $\rho(x/\lambda)\le1$, then an integer $q\ge0$ with $\lambda/\delta\le2^q$. Iterating \eqref{scale} yields
\[
\rho\left(\frac{x}{\delta}\right)\le4^q\rho\left(\frac{x}{\lambda}\right)<\infty,\quad
\rho\left(\frac{x-P_nx}{\delta}\right)\to0.
\]
By \eqref{lux}, $\|x-P_nx\|_X\le\delta$ for all sufficiently large $n$. Thus $P_nx\to x$ in $X$. On each interval $[\delta,\infty)$ the series defining $\rho(x/\lambda)$ is dominated by the summable series for $\rho(x/\delta)$. Hence $\lambda\mapsto\rho(x/\lambda)$ is continuous on $(0,\infty)$. For $x\ne0$ it decreases strictly from infinity to zero, so
\begin{equation}\label{unitmod}
\rho\left(\frac{x}{\|x\|_X}\right)=1\quad(x\ne0).
\end{equation}
By the symmetries of $\rho$, the normalized vectors $M^{-1}(1)\delta_i$ form a $1$-symmetric basis.

By \cite[Theorem~3.3.9]{Schlumprecht}, it suffices for (ii) to show that the basis is boundedly complete and shrinking. To check bounded completeness, suppose
\[
\sup_n\left\|\sum_{i=1}^n a_i\delta_i\right\|_X\le K\quad(K>0).
\]
By \eqref{unitmod} and monotone convergence,
\[
\rho\left(\frac{(a_i)_i}{K}\right)=\lim_n\rho\Big(\sum_{i=1}^n\frac{a_i}{K}\delta_i\Big)\le1.
\]
The sequence $(a_i)_i$ therefore belongs to $X$, and its partial sums converge in norm.

To prove that the basis is shrinking, first take disjoint unit vectors $u_1,\ldots,u_n$ in $X$. For $0<a\le1$, disjointness, \eqref{scale} and \eqref{unitmod} imply
\[
\rho\Big(a\sum_{i=1}^n u_i\Big)=\sum_{i=1}^n\rho(au_i)\le C'a^{\frac{3}{2}}n.
\]
Taking $C'\ge1$ and $a:=(C'n)^{-2/3}$, we obtain
\[
\left\|\sum_{i=1}^n u_i\right\|_X\le (C'n)^{\frac{2}{3}}.
\]
Suppose there were a functional $\varphi\in X^*$ for which $P_m^*\varphi$ failed to converge to $\varphi$ in norm. Since $I-P_m$ is contractive,
\[
\|\varphi-P_m^*\varphi\|
=\|\varphi|_{(I-P_m)X}\|\downarrow \beta>0.
\]
Finite sequences are dense in each tail. Choosing successive finitely supported unit vectors $u_i$ in these tails and adjusting their phases, we could arrange $\operatorname{Re}\varphi(u_i)\ge\delta:=\beta/2$ for every $i$. This would imply
\[
n\delta\le\operatorname{Re}\varphi\Big(\sum_{i=1}^n u_i\Big)\le\|\varphi\|(C'n)^{\frac{2}{3}}
\]
for every $n$, a contradiction. Thus $P_n^*\varphi\to\varphi$ in norm for every $\varphi\in X^*$.

The basis is therefore shrinking, which proves (ii).

We next turn to (iii). Let $(\sigma_i)$ be independent random signs with $\mathbb P(\sigma_i=1)=\mathbb P(\sigma_i=-1)=1/2$. A Banach space $X$ has type $2$ if there is a constant $T>0$ such that for every finite family $x_1,\ldots,x_n\in X$,
\begin{equation}\label{type2}
\mathbb E\left\|\sum_{i=1}^n\sigma_i x_i\right\|_X^2
\le T^2\sum_{i=1}^n\|x_i\|_X^2.
\end{equation}
We test \eqref{type2} on the coordinate vectors. Put
\[
v_n:=\frac{1}{\sqrt n}\sum_{i=1}^n\delta_i,\quad
\tau_{m_j}(v_n)^2=\left(1-\frac{m_j}{n}\right)_+.
\]
Let $n=2m_l$. By sign invariance, \eqref{equiv} and \eqref{N},
\begin{align*}
\frac{1}{n}\mathbb E\left\|\sum_{i=1}^n\sigma_i\delta_i\right\|_X^2
=&\|v_n\|_X^2\ge N(v_n)^2\\
\ge&1+\frac{1}{2}\sum_{j=1}^l2^j=2^l.
\end{align*}
By \eqref{type2} the left side would be at most $T^2\|\delta_1\|_X^2$ for every $l$. Thus $X$ fails to have type $2$.

If $S\colon X\to H$ were an isomorphism onto a Hilbert space, then by independence and $\mathbb E(\sigma_i\sigma_j)=0$ for $i\ne j$, we would have
\begin{align*}
\mathbb E\left\|\sum_{i=1}^n\sigma_i x_i\right\|_X^2
\le& \|S^{-1}\|^2\,\mathbb E\left\|\sum_{i=1}^n\sigma_i Sx_i\right\|_H^2\\
=&\|S^{-1}\|^2\sum_{i=1}^n\|Sx_i\|_H^2
\le\|S^{-1}\|^2\|S\|^2\sum_{i=1}^n\|x_i\|_X^2.
\end{align*}
This would imply \eqref{type2} with $T=\|S^{-1}\|\|S\|$.
\end{proof}

\subsection*{Constant blocks and finite-dimensional factorizations}

We now represent the weighted quantity in \eqref{weighted} by disjoint constant blocks in $X$. The block estimates themselves use only $m_1\ge16$ and $m_{j+1}\ge m_j^4$. The full condition \eqref{growth} enters through the support estimates \eqref{counts} used in proving \eqref{fin}.

For each scalar coordinate $r$ of $z_j$ choose a block $I_{jr}$ of length $m_j$ if $j\ge1$ and of length one if $j=0$. We take all these blocks pairwise disjoint and define
\[
Fz:=\sum_{j=0}^J\sum_r\frac{z_j(r)}{\sqrt{|I_{jr}|}}\mathbf{1}_{I_{jr}}.
\]
This representation leads to a uniform factorization for every finite-dimensional subspace of $X$. Block averaging projects onto $F\mathcal Z$. For $E$ in a finite coordinate section, the copy of $E$ constructed below lies in $F\mathcal Z$ and may be a proper subspace of it.

\begin{lemma}\label{lem:finite}
Suppose $m_1\ge16$ and \eqref{growth} holds.
\begin{enumerate}[\upshape(i)]
\item For each input space $\mathcal Z$ of Section~\ref{sec:finite}, the map $F$ satisfies
\begin{equation}\label{real}
\frac{1}{5}Z(z)^2\le N(Fz)^2\le 3Z(z)^2\quad(z\in\mathcal Z),
\end{equation}
and there is a contractive projection of $X$ onto $F\mathcal Z$.
\item There exists an absolute constant $K$ such that for every finite-dimensional subspace $E$ of $X$ there are operators
\[
A_E\colon E\to X,\quad B_E\colon X\to E
\]
such that
\[
B_EA_E=I_E,\quad\max\{\|A_E\|,\|B_E\|\}\le K.
\]
Moreover, $A_E(E)$ is contained in a finite coordinate section of $X$.
\end{enumerate}
\end{lemma}

\begin{proof}
Splitting each scalar into a constant block preserves its squared Euclidean norm. Any $m$ coordinates of $Fz$ meet at most $m$ blocks, so the sum of their squared moduli is at most the corresponding sum for the $m$ largest coordinates of $z$ in modulus. Consequently,
\[
|Fz|=|z|,\quad\tau_m(Fz)\ge\tau_m(z)\quad(m\ge0).
\]
If $j>s\ge1$, then $m_j\ge2m_s$. Deleting $m_s$ entries therefore leaves at least half the squared norm of each block of index $j$. Summing the resulting bounds with weights $2^s$ yields
\[
\tau_{m_s}(Fz)^2\ge\frac{1}{2}\sum_{s<j\le J}|z_j|^2,\quad
\sum_{s\ge1}2^s\tau_{m_s}(Fz)^2\ge\frac{1}{2}\sum_{j=2}^J(2^j-2)|z_j|^2.
\]
Since $2^j-2\ge 2^{j-1}$ for $j\ge2$, it follows that
\[
\sum_{j=2}^J2^j|z_j|^2\le 4\sum_{s\ge1}2^s\tau_{m_s}(Fz)^2
=4\big(N(Fz)^2-|z|^2\big).
\]
Using $N(z)\le N(Fz)$ and $|z_1|\le |z|$ in \eqref{weighted}, we obtain
\begin{align*}
Z(z)^2\le& N(Fz)^2+2|z|^2+4\big(N(Fz)^2-|z|^2\big)\\
=&5N(Fz)^2-2|z|^2\le5N(Fz)^2.
\end{align*}

For the reverse inequality, fix $s\ge1$ and select the $m_s$ largest coordinates of $z$ in modulus, or all coordinates if there are fewer. Among the selected coordinates, retain the entire block in $Fz$ for each coordinate belonging to $z_j$ with $0\le j\le\min\{s,J\}$. These blocks occupy at most $m_s^2\le m_{s+1}$ positions. Hence
\[
\tau_{m_{s+1}}(Fz)^2\le\tau_{m_s}(z)^2+\sum_{s<j\le J}|z_j|^2.
\]
Using $\tau_{m_1}(Fz)\le |z|$ and summing, we obtain
\begin{align*}
N(Fz)^2\le&3|z|^2+2\sum_{s\ge1}2^s\tau_{m_s}(z)^2
+2\sum_{j=2}^J(2^j-2)|z_j|^2\\
\le&3Z(z)^2.
\end{align*}
This proves \eqref{real}.

For $x\in X$ and any disjoint family $\mathcal I$ of finite nonempty blocks, define the average coordinatewise by
\begin{equation}\label{avg}
P_{\mathcal I}x:=\sum_{I\in\mathcal I}\left(\frac{1}{|I|}\sum_{i\in I}x_i\right)\mathbf{1}_I.
\end{equation}
Let $v:=P_{\mathcal I}x$. By convexity on each block, for every $\lambda>0$ we have
\[
\rho\left(\frac{v}{\lambda}\right)
\le\sum_{I\in\mathcal I}\sum_{i\in I}M\left(\frac{|x_i|}{\lambda}\right)
\le\rho\left(\frac{x}{\lambda}\right).
\]
Thus $v\in X$ and $\|v\|_X\le\|x\|_X$. Since $P_{\mathcal I}$ fixes all sequences in $X$ that are constant on each block and vanish elsewhere, it is a projection onto this subspace.

To verify norm convergence in \eqref{avg}, let
\[
\mathcal I_n:=\{I\in\mathcal I:I\cap\{1,\ldots,n\}\ne\varnothing\}.
\]
The family $\mathcal I_n$ has at most $n$ members. For every finite $\mathcal F$ with $\mathcal I_n\subseteq\mathcal F\subseteq\mathcal I$, the difference $v-P_{\mathcal F}x$ is obtained from $v-P_nv$ by deleting coordinates. Hence by Lemma~\ref{lem:basis}(i),
\begin{equation}\label{blocktail}
\|v-P_{\mathcal F}x\|_X\le\|v-P_nv\|_X\to0
\quad(n\to\infty).
\end{equation}
Taking $\mathcal I=\{I_{jr}\}$ yields $\operatorname{ran}P_{\mathcal I}=F\mathcal Z$, as required in (i).

For (ii), first consider a subspace $E\subset\K^n$ as in \eqref{fin}, now with the norm inherited from $X$. Define
\begin{equation}\label{secfact}
A_E:=FC_{J+1}^*|_E,\quad B_E:=PC_{J+1}F^{-1}P_{\mathcal I}.
\end{equation}
Here $F^{-1}$ acts on $F\mathcal Z=\ran P_{\mathcal I}$. For $x\in E$ we combine \eqref{equiv}, \eqref{real} and \eqref{fin} to obtain
\begin{align*}
\|A_Ex\|_X
\le& C_M N(FC_{J+1}^*x)
\le\sqrt3\,C_M Z(C_{J+1}^*x)\\
\le&\sqrt3\,C_M C_a N(x)
\le\sqrt3\,C_M C_a\|x\|_X.
\end{align*}
For $v\in X$ put $z:=F^{-1}P_{\mathcal I}v$. By \eqref{equiv}, \eqref{fin}, \eqref{real} and the contractivity of $P_{\mathcal I}$,
\begin{align*}
\|B_Ev\|_X
\le& C_M N(PC_{J+1}z)\le C_M C_s Z(z)\\
\le&\sqrt5\,C_M C_s N(P_{\mathcal I}v)
\le\sqrt5\,C_M C_s\|v\|_X.
\end{align*}
Since $P_{\mathcal I}F=F$, we have
\[
B_EA_E=PC_{J+1}C_{J+1}^*|_E=I_E.
\]
Both norm bounds are uniform over all subspaces of finite coordinate sections.

Finally, fix a nonzero finite-dimensional subspace $F_0\subset X$. By Lemma~\ref{lem:basis}(i), $P_ny\to y$ for each $y\in F_0$. Since $\|I-P_n\|\le1$, a finite net in the compact unit sphere of $F_0$ shows that this convergence is uniform on that sphere. Choose $n$ so that
\[
\|(I-P_n)y\|_X\le\frac{1}{2}\|y\|_X\quad(y\in F_0).
\]
Hence
\[
S:=P_n|_{F_0}\colon F_0\to E:=P_n F_0,\quad
\frac{1}{2}\|y\|_X\le\|Sy\|_X\le\|y\|_X\quad(y\in F_0).
\]
In particular $\|S\|\le1$ and $\|S^{-1}\|\le2$. With the maps in \eqref{secfact} for this $E$, put
\[
A_{F_0}:=A_ES,\quad B_{F_0}:=S^{-1}B_E,\quad
B_{F_0}A_{F_0}=S^{-1}B_EA_ES=I_{F_0}.
\]
Combining the preceding estimates, we obtain
\[
\|A_{F_0}\|\le\sqrt3\,C_M C_a,\quad
\|B_{F_0}\|\le2\sqrt5\,C_M C_s.
\]
We may therefore take
\[
K:=C_M\max\{\sqrt3\,C_a,2\sqrt5\,C_s\}.
\]
The range of $A_{F_0}$ lies in the finite coordinate section containing all the blocks $I_{jr}$. For $F_0=\{0\}$ we take both maps to be zero.
\end{proof}

We now prove a uniform estimate for local unconditional structure. For a finite-dimensional subspace $E$ of a closed subspace $Y\subset X$, choose a finite coordinate section $U$ containing $A_E(E)$ as in Lemma~\ref{lem:finite}(ii). Then
\[
S:=A_E\colon E\to U,\quad T:=i_{E,Y}B_E|_U\colon U\to Y
\]
satisfy
\[
TS=i_{E,Y}B_EA_E=i_{E,Y},\quad
\|S\|\|T\|\le K^2.
\]
By Lemma~\ref{lem:basis}(i), $U$ has a $1$-unconditional basis. Thus
\[
\sup\{\chi_u(Y):Y\subset X,\ Y\text{ closed},\ Y\ne\{0\}\}\le K^2.
\]
Here $U$ need not lie in $Y$. In Section~\ref{sec:closed} we prove Theorem~\ref{main} for any $C_\ast>K^2$.

\section{Complemented copies of closed subspaces}\label{sec:closed}

We shall use Lemma~\ref{lem:finite}(ii) to factor the identity on each closed subspace of $X$ through an ultrapower of $X$. To return to $X$, we first identify a Hilbert subspace of the ultrapower and a complementary coordinate subspace. We then show that every separable subspace of the ultrapower lies in the sum of a coordinate subspace indexed by a countable set and a separable Hilbert subspace. This sum embeds in $X$ with arbitrarily small distortion above one, and its image is the range of a contractive projection.

\subsection*{The Hilbert subspace of the ultrapower}

By Zorn's lemma the cofinite filter on $\N$ extends to a maximal proper filter $\mathcal U$. This is a free ultrafilter. It contains all cofinite sets, is closed under taking supersets and finite intersections, and contains exactly one of $S,\N\setminus S$ for every $S\subset\N$. For a bounded scalar sequence $(b_l)$ we define its ultralimit by
\[
b=\lim_{\mathcal U} b_l
\quad\Longleftrightarrow\quad
\{l:|b_l-b|<\delta\}\in\mathcal U\quad(\delta>0).
\]
The ultrafilter property and compactness of the closure of the range ensure existence and uniqueness. For a finite family of bounded scalar sequences, taking ultralimits commutes with applying a function continuous on the closure of their joint range. We define the ultrapower of $X$ by
\[
\mathcal N_{\mathcal U}:=\{(x_l)\in\ell_\infty(X):\lim_{\mathcal U}\|x_l\|_X=0\},\quad
X_{\mathcal U}:=\ell_\infty(X)/\mathcal N_{\mathcal U}.
\]
The subspace $\mathcal N_{\mathcal U}$ is closed and the quotient norm is
\[
\|[x_l]\|_{X_{\mathcal U}}=\lim_{\mathcal U}\|x_l\|_X.
\]
Indeed, the ultralimit does not depend on the representative and is at most the supremum norm of every representative. Conversely, let $b:=\lim_{\mathcal U}\|x_l\|_X$ and $\delta>0$. Replacing $x_l$ by zero whenever $\|x_l\|_X>b+\delta$ leaves the class unchanged and yields a representative of supremum norm at most $b+\delta$. The quotient is complete since $\mathcal N_{\mathcal U}$ is closed.

For Nakano sums of finite-dimensional spaces, the kernel of the weak ultralimit projection is a Hilbert space when the exponents tend to two and the Jordan--von Neumann constants of the summands tend to one \cite[Proposition~3.1]{HR}. We use a similar parallelogram argument for a subspace defined by the supremum of the coordinate moduli.

\begin{lemma}\label{lem:hilbert}
For the space $X$ of Lemma~\ref{lem:orlicz} and a free ultrafilter $\mathcal U$ on $\N$, the subspace
\[
D:=\{[x_l]:\lim_{\mathcal U}\|x_l\|_\infty=0\}
\]
is closed in $X_{\mathcal U}$ and is a Hilbert space in the inherited norm. Moreover,
\begin{equation}\label{diffuse}
\|[x_l]\|_{X_{\mathcal U}}^2=\lim_{\mathcal U}\rho(x_l)\quad([x_l]\in D).
\end{equation}
\end{lemma}

\begin{proof}
The subspace $D$ is closed because it is the kernel of the continuous seminorm
\[
p([x_l]):=\lim_{\mathcal U}\|x_l\|_\infty\le\|[x_l]\|_{X_{\mathcal U}}.
\]
Fix $[x_l]\in D$. Let $b_l:=\|x_l\|_X$ and choose an integer $q\ge0$ with $\sup_l b_l\le 2^q$. By \eqref{scale} and \eqref{unitmod}, $\rho(x_l)\le4^q$ for all $l$. For $x_l\ne0$, monotonicity of $\alpha$ and \eqref{ratio} imply
\[
\alpha\left(\log\frac{1}{\|x_l\|_\infty}\right)\,|x_l|^2\le\rho(x_l).
\]
Since $\lim_{\mathcal U}\|x_l\|_\infty=0$ and $\alpha(u)\to\infty$ as $u\to\infty$, it follows that
\[
\lim_{\mathcal U}|x_l|=0.
\]
For $b_l>0$, \eqref{unitmod} and \eqref{lip} yield
\[
|\rho(x_l)-b_l^2|
=|\rho(x_l)-b_l^2\rho\left(\frac{x_l}{b_l}\right)|\le C|\log b_l|\,|x_l|^2.
\]
If $\lim_{\mathcal U}b_l>0$, then $\log b_l$ is bounded on a member of $\mathcal U$. If $\lim_{\mathcal U}b_l=0$, we use $|x_l|\le b_l$ and $t^2|\log t|\to0$ as $t\downarrow0$. When $b_l=0$ the error vanishes. In either case $\lim_{\mathcal U}(\rho(x_l)-b_l^2)=0$, which proves \eqref{diffuse}.

For scalars $a,b$ with $r:=\max\{|a|,|b|\}>0$, \eqref{lip} implies
\[
|M(t)-t^2 \alpha\left(\log\frac{1}{r}\right)|\le C t^2|\log\frac{t}{r}|\le C'r^2\quad(0<t\le2r).
\]
The last inequality follows from the boundedness of $u^2|\log u|$ on $(0,2]$, and the error is zero at $t=0$. For $t=|a+b|,|a-b|,|a|,|b|$ we replace $M(t)$ by the same quadratic function $t^2\alpha(\log(1/r))$. Since $|a+b|^2+|a-b|^2=2|a|^2+2|b|^2$, the quadratic terms cancel. Applying this estimate coordinatewise and using $r^2\le |a|^2+|b|^2$, we obtain
\begin{align*}
&|\rho(x_l+y_l)+\rho(x_l-y_l)-2\rho(x_l)-2\rho(y_l)|\\
&\quad\le C(|x_l|^2+|y_l|^2).
\end{align*}
For $x=[x_l]$ and $y=[y_l]$ in $D$, the right side tends to zero along $\mathcal U$. Taking ultralimits and using \eqref{diffuse}, we obtain
\[
\|x+y\|^2+\|x-y\|^2=2\|x\|^2+2\|y\|^2.
\]
By polarization the norm on $D$ comes from an inner product. Since $D$ is complete, it is a Hilbert space.
\end{proof}

\subsection*{The coordinate projection}

We next identify the coordinate part of $X_{\mathcal U}$. Let
\[
\Gamma:=\N^{\N}/{\sim},\quad
(i_l)\sim(j_l)\ \Longleftrightarrow\ \{l:i_l=j_l\}\in\mathcal U.
\]
For $\gamma=[i_l]\in\Gamma$ define
\[
u_\gamma:=[\delta_{i_l}],\quad c_\gamma([x_l]):=\lim_{\mathcal U}x_l(i_l).
\]
The definitions are independent of the representatives by the equivalence relation and the bound $\|x_l\|_\infty\le\|x_l\|_X$. Let $X(\Gamma)$ be the completion of the finitely supported scalar families on $\Gamma$ in the norm
\[
\|a\|_{X(\Gamma)}:=\inf\left\{\lambda>0:\sum_{\gamma\in\Gamma}M\left(\frac{|a_\gamma|}{\lambda}\right)\le1\right\}.
\]

By allowing the coordinate indices to vary with $l$, we obtain a projection whose kernel is precisely the Hilbert space of Lemma~\ref{lem:hilbert}.

\begin{lemma}\label{lem:coordinates}
For the preceding choices of $X,\mathcal U$ and $\Gamma$, the following assertions hold.
\begin{enumerate}[\upshape(i)]
\item The closed linear span of the vectors $u_\gamma$ is isometric to $X(\Gamma)$. There is a contractive projection $\mathcal P$ of $X_{\mathcal U}$ onto this copy with
\[
\ker\mathcal P=D,\quad \|I-\mathcal P\|\le1.
\]
\item For every separable subspace $S_0\subset X_{\mathcal U}$ there are a countable set $\Gamma_0\subset\Gamma$ and a separable closed subspace $H_0\subset D$ such that
\[
S_0\subset W:=X(\Gamma_0)\oplus H_0\subset X_{\mathcal U}.
\]
The direct sum carries the norm inherited from $X_{\mathcal U}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $S\subset\Gamma$ be finite. Choose a representative $(i_l^\gamma)_l$ for each $\gamma\in S$. By closure under finite intersections,
\[
\bigcap_{\substack{\beta,\gamma\in S\\\beta\ne\gamma}}
\{l:i_l^\beta\ne i_l^\gamma\}\in\mathcal U.
\]
Thus the chosen coordinates are simultaneously distinct on a member of $\mathcal U$. By symmetry and contractivity of coordinate projections, for every $x=[x_l]\in X_{\mathcal U}$ we have
\[
\left\|\sum_{\gamma\in S}a_\gamma u_\gamma\right\|_{X_{\mathcal U}}
=\|(a_\gamma)_{\gamma\in S}\|_X
\]
and
\[
\|(c_\gamma(x))_{\gamma\in S}\|_X\le\|x\|_{X_{\mathcal U}}.
\]
For the inequality we used continuity of the norm on the finite-dimensional coordinate section when taking the ultralimit. By the Euclidean lower bound in \eqref{equiv},
\[
\sum_{\gamma\in S}|c_\gamma(x)|^2\le\|x\|_{X_{\mathcal U}}^2.
\]
For every integer $q\ge1$, at most $q^2\|x\|_{X_{\mathcal U}}^2$ coefficients have modulus at least $1/q$. The set of nonzero coefficients is therefore at most countable. For any enumeration, the preceding estimates show that every partial sum has norm at most $\|x\|_{X_{\mathcal U}}$. By bounded completeness, proved in Lemma~\ref{lem:basis}, and symmetry, the series
\[
\mathcal P x:=\sum_{\gamma\in\Gamma}c_\gamma(x)u_\gamma
\]
converges in norm independently of the order. The estimates on finite sets imply $\|\mathcal P\|\le1$. Since $c_\beta(u_\gamma)=\mathbf{1}_{\{\beta=\gamma\}}$, the operator $\mathcal P$ fixes each $u_\gamma$ and is a projection onto the isometric copy of $X(\Gamma)$.

Every coefficient vanishes on $D$, so $D\subset\ker\mathcal P$. Conversely, let $[x_l]\in\ker\mathcal P$ and choose $i_l$ with $|x_l(i_l)|\ge\|x_l\|_\infty/2$. Then
\[
\lim_{\mathcal U}\|x_l\|_\infty\le 2|c_{[i_l]}([x_l])|=0.
\]
Thus $\ker\mathcal P=D$. To estimate the complementary projection, put $\mathcal P_Sx=\sum_{\gamma\in S}c_\gamma(x)u_\gamma$ for finite $S\subset\Gamma$. For any fixed representatives as above, set $F_l=\{i_l^\gamma:\gamma\in S\}$. Then
\[
(I-\mathcal P_S)x=[\,x_l-\mathbf 1_{F_l}x_l\,].
\]
Indeed, on a member of $\mathcal U$ the selected coordinates are distinct, and the finitely many differences $x_l(i_l^\gamma)-c_\gamma(x)$ tend to zero along $\mathcal U$, hence also in the norm of the corresponding finite section. Deleting coordinates is contractive on $X$, so $\|(I-\mathcal P_S)x\|\le\|x\|$. Letting $S$ exhaust the countable support of the coefficients of $x$, we obtain $\|I-\mathcal P\|\le1$.

To prove (ii), fix a separable subspace $S_0$ of $X_{\mathcal U}$ and a dense sequence $(s_i)$ in $S_0$. Let
\[
\Gamma_0:=\bigcup_i\{\gamma:c_\gamma(s_i)\ne0\},\quad
H_0:=\overline{\operatorname{span}}\{(I-\mathcal P)s_i:i\ge1\}\subset D.
\]
The set $\Gamma_0$ is countable and $H_0$ is a separable Hilbert space. With $X(\Gamma_0)$ identified with its coordinate copy, we have
\[
S_0\subset W:=X(\Gamma_0)\oplus H_0,\quad
\|\mathcal P\|\le1,\quad \|I-\mathcal P\|\le1.
\]
Indeed, $W$ contains every $s_i$. It is closed because $X(\Gamma_0)$ and $H_0$ are closed and the two component projections are continuous.
\end{proof}

\subsection*{\texorpdfstring{A complemented copy of $W$ in $X$}{A complemented copy of W in X}}

We use disjoint constant blocks for the Hilbert component, as in the construction of complemented subspaces of Orlicz sequence spaces in \cite[p.~389]{LTOrlicz}. To control the distortion of the whole sum, we first compute how the two components contribute to the norm inherited from $X_{\mathcal U}$.

\begin{lemma}\label{lem:embedding}
For every $W$ as in Lemma~\ref{lem:coordinates}(ii) and every $\varepsilon>0$ there exist operators $J_W\colon W\to X$ and $L_W\colon X\to W$ such that
\[
L_WJ_W=I_W,\quad \|J_W\|\le1+\varepsilon,\quad \|L_W\|\le1.
\]
Moreover, $J_WL_W$ is a contractive projection onto $J_W(W)$.
\end{lemma}

\begin{proof}
For a finite set $S\subset\Gamma_0$ write
\[
a:=\sum_{\gamma\in S}a_\gamma u_\gamma,\quad
d=[d_l]\in H_0,\quad w:=a+d.
\]
Choose representatives $(i_l^\gamma)_l$ of the elements of $S$ as in Lemma~\ref{lem:coordinates} and put $a_l:=\sum_{\gamma\in S}a_\gamma\delta_{i_l^\gamma}$. For each $\lambda>0$ we claim that
\begin{equation}\label{split}
\lim_{\mathcal U}\rho\left(\frac{a_l+d_l}{\lambda}\right)
=\sum_{\gamma\in S}M\left(\frac{|a_\gamma|}{\lambda}\right)
 +\frac{\|d\|^2}{\lambda^2}=:\Phi_w(\lambda).
\end{equation}
Indeed, the selected coordinates are distinct on a member of $\mathcal U$. For these $l$,
\begin{align*}
&\rho\left(\frac{a_l+d_l}{\lambda}\right)-\rho\left(\frac{d_l}{\lambda}\right)\\
&\quad=\sum_{\gamma\in S}
\left[
M\left(\frac{|a_\gamma+d_l(i_l^\gamma)|}{\lambda}\right)
-M\left(\frac{|d_l(i_l^\gamma)|}{\lambda}\right)
\right].
\end{align*}
Since $\lim_{\mathcal U}\|d_l\|_\infty=0$, by continuity of $M$ we obtain the finite sum in \eqref{split} upon taking the ultralimit. By \eqref{diffuse} applied to $d/\lambda\in D$,
\[
\lim_{\mathcal U}\rho\left(\frac{d_l}{\lambda}\right)=\frac{\|d\|^2}{\lambda^2},
\]
which proves \eqref{split}.

Suppose $\|w\|=1$. Since $\lim_{\mathcal U}\|a_l+d_l\|_X=1$, for each $\lambda>1$ the inequality $\|a_l+d_l\|_X<\lambda$ holds on a member of $\mathcal U$. For $0<\lambda<1$ we have the reverse inequality on a member of $\mathcal U$. By \eqref{lux} and \eqref{split},
\[
\Phi_w(\lambda)\le1\quad(\lambda>1),\quad
\Phi_w(\lambda)\ge1\quad(0<\lambda<1).
\]
Since $\Phi_w$ is continuous at $\lambda=1$, we obtain
\begin{equation}\label{unitmix}
\sum_{\gamma\in S} M(|a_\gamma|)+\|d\|^2=1.
\end{equation}

Let $(h_i)$ be an orthonormal basis of $H_0$, finite or countable, indexed from $1$ when nonempty. Let $L>0$ be a Lipschitz constant for $\alpha$ in \eqref{lip}. Choose successive finite intervals $\mathcal B_i\subset\N$ of lengths $n_i$, leaving at least one unused coordinate between consecutive intervals. We may choose the lengths so large that
\[
r_i:=M^{-1}\left(\frac{1}{n_i}\right),\quad
s_i:=\log\frac{1}{r_i},\quad
\alpha(s_i)\ge 2^i\max\left\{1,\frac{L}{\varepsilon}\right\},
\]
since $\alpha(u)\to\infty$ as $u\to\infty$. By \eqref{ratio} with $t=r_i$, the blocks $f_i:=r_i\mathbf 1_{\mathcal B_i}$ satisfy
\[
\rho(f_i)=n_iM(r_i)=n_i r_i^2\alpha(s_i)=1.
\]
On the unused coordinates choose a coordinate copy of $X(\Gamma_0)$ and denote its isometric embedding by $J_0$.

On the dense subspace where $a$ and $d=\sum_i b_i h_i$ are finite sums, set
\[
J_W(a+d):=J_0a+\sum_i b_i f_i.
\]
For a unit vector $w=a+d$ in this subspace, we obtain from \eqref{unitmix} and orthonormality
\[
\sum_{\gamma\in S}M(|a_\gamma|)+\sum_i|b_i|^2=1,\quad |b_i|\le1.
\]
By disjointness, \eqref{ratio} and \eqref{lip},
\begin{align*}
0\le \rho(J_Ww)-1
 =&\sum_{b_i\ne0}|b_i|^2
 \frac{\alpha\left(s_i+\log\frac{1}{|b_i|}\right)-\alpha(s_i)}{\alpha(s_i)}\\
 \le&\varepsilon\sum_{b_i\ne0}2^{-i}|b_i|^2\log\frac{1}{|b_i|}
 \le\varepsilon,
\end{align*}
where $t^2\log(1/t)\le1$ for $0<t\le1$. By \eqref{unitmod} and convexity, $1\le\|J_Ww\|_X\le1+\varepsilon$. By homogeneity and density, $J_W$ extends to all of $W$ and satisfies
\[
\|w\|\le\|J_Ww\|_X\le(1+\varepsilon)\|w\|\quad(w\in W).
\]

Let $\mathcal I$ consist of the blocks $\mathcal B_i$ and the singleton blocks on the coordinates used by $J_0$. The contractive projection $P_{\mathcal I}$ of \eqref{avg} fixes $J_W(W)$. Conversely, for $v=P_{\mathcal I}x$ the finite sums $P_{\mathcal I_n}x$ lie in $J_W(W)$ and converge to $v$ by \eqref{blocktail}. Since $J_W(W)$ is closed, $P_{\mathcal I}X=J_W(W)$. Hence we can take
\begin{equation}\label{contain}
L_W:=J_W^{-1}P_{\mathcal I},\quad
L_WJ_W=I_W,\quad J_WL_W=P_{\mathcal I}.
\end{equation}
By the lower bound for $J_W$, we have $\|L_W\|\le1$. The argument also covers the case in which either summand is zero.
\end{proof}

We can now prove Theorem~\ref{main}. The passage from finite-dimensional factorizations to a factorization through an ultrapower is a special case of a result of Pietsch \cite[Theorem~6.6]{Pietsch}. We include the argument for our setting, using separability and reflexivity to work with an increasing sequence of finite-dimensional subspaces and weak ultralimits. We then apply Lemma~\ref{lem:embedding} to return from the ultrapower to $X$.

\begin{proof}[Proof of Theorem~\ref{main}]
Choose $(m_j)$ as in Section~\ref{sec:finite} and let $X$ be the space of Lemma~\ref{lem:orlicz}. By Lemma~\ref{lem:basis}(i)--(iii), $X$ is reflexive, has a $1$-symmetric basis and fails to have type $2$. In particular, $X$ is not isomorphic to a Hilbert space.

Fix an arbitrary closed subspace $Y\subset X$. Since $X$ has a countable basis, $Y$ is separable. Choose increasing finite-dimensional subspaces $Y_l\subset Y$ with dense union. By Lemma~\ref{lem:finite}(ii), for each $l$ there are maps
\[
A_l\colon Y_l\to X,\quad B_l\colon X\to Y_l,\quad
B_l A_l=I_{Y_l},\quad \|A_l\|,\ \|B_l\|\le K.
\]
For $y\in\bigcup_l Y_l$ define
\[
\widetilde A y:=[v_l(y)],\quad v_l(y):=
\begin{cases}
A_l y&y\in Y_l,\\
0&y\notin Y_l.
\end{cases}
\]
Each finite subset of the union lies in $Y_l$ for all sufficiently large $l$. Hence $\widetilde A$ is linear in the quotient. Since
\[
\|\widetilde A y\|_{X_{\mathcal U}}=\lim_{\mathcal U}\|v_l(y)\|_X\le K\|y\|_X,
\]
the map extends continuously to $Y$.

By Lemma~\ref{lem:basis}(ii), $X$ is reflexive, and so is its closed subspace $Y$. For $[x_l]\in X_{\mathcal U}$ the formula
\[
\varphi\mapsto\lim_{\mathcal U}\varphi(B_l x_l)\quad(\varphi\in Y^*)
\]
defines an element of $Y^{**}$ of norm at most $K\lim_{\mathcal U}\|x_l\|_X$, independent of the representative. Identifying $Y^{**}$ with $Y$, we obtain a linear map
\[
\widetilde B[x_l]:=\operatorname{weak}\!\lim_{\mathcal U}B_lx_l\in Y,\quad
\|\widetilde B\|\le K.
\]
For $y\in\bigcup_lY_l$, the identity $B_lv_l(y)=y$ holds for all sufficiently large $l$. Hence $\widetilde B\widetilde A y=y$ on the union, and $\widetilde B\widetilde A=I_Y$ by continuity.

The range $S_0:=\widetilde A(Y)$ is separable. By Lemma~\ref{lem:coordinates}(ii), it lies in a sum $W=X(\Gamma_0)\oplus H_0$, where $H_0$ is a closed subspace of the Hilbert space in Lemma~\ref{lem:hilbert}. Fix $\varepsilon>0$. Applying Lemma~\ref{lem:embedding} to $W$ with this $\varepsilon$ and using \eqref{contain}, we define
\[
A:=J_W\widetilde A\colon Y\to X,\quad
B:=(\widetilde B|_W)L_W\colon X\to Y.
\]
Using \eqref{contain} and $\widetilde B\widetilde A=I_Y$, we obtain
\[
BA=(\widetilde B|_W)L_WJ_W\widetilde A=I_Y.
\]
To distinguish the two projections on $X$, put
\[
Q_W:=\widetilde A(\widetilde B|_W)\colon W\to W.
\]
Its range lies in $\widetilde A(Y)$ and $Q_W\widetilde A=\widetilde A$. Hence $Q_W$ is a projection onto $\widetilde A(Y)$ with $\|Q_W\|\le K^2$. By \eqref{contain} and the definitions of $A,B$,
\begin{equation}\label{projpair}
J_WL_W=P_{\mathcal I},\quad
AB=J_WQ_WL_W=J_W\widetilde A(\widetilde B|_W)L_W.
\end{equation}
The first projection in \eqref{projpair} has range $J_W(W)$ and norm at most one. Since $BA=I_Y$, the second has range $A(Y)$ and satisfies
\[
\|AB\|\le\|A\|\|B\|
\le K^2\|J_W\|\|L_W\|\le(1+\varepsilon)K^2.
\]
Thus we may prescribe any $C_\ast>K^2$ in Theorem~\ref{main} by taking $\varepsilon=C_\ast/K^2-1$. In particular, $C_\ast=2K^2$ works for all closed subspaces of $X$.
\end{proof}

We finish by comparing the best uniform estimates for finite-dimensional and closed subspaces. For a closed subspace $Y$ of the space $X$ constructed above, put
\[
\gamma_X(Y):=\inf\big\{\|A\|\|B\|:
A\colon Y\to X,\ B\colon X\to Y,\ BA=I_Y\big\},
\]
where the infimum is over continuous linear operators. In particular, $\gamma_X(\{0\})=0$.

We can now state the quantitative consequence of the proof of Theorem~\ref{main}.

\begin{corollary}\label{gamma}
Let $X$ be the space constructed in Section~\ref{sec:orlicz} with $(m_j)$ as in Section~\ref{sec:finite}. For $K$ as in Lemma~\ref{lem:finite}(ii), we have
\[
\sup_{\substack{Y\subset X\\Y\text{ closed}}}\gamma_X(Y)
=\sup_{\substack{E\subset X\\\dim E<\infty}}\gamma_X(E)
=:\Lambda_f\le K^2.
\]
\end{corollary}

\begin{proof}
It follows from Lemma~\ref{lem:finite}(ii) that $\Lambda_f\le K^2$. Every finite-dimensional subspace is closed, so it remains to prove $\gamma_X(Y)\le\Lambda_f$ for each closed $Y\subset X$.

Fix $Y$ and $\eta>0$. Choose increasing finite-dimensional subspaces $Y_l\subset Y$ with dense union. For each $Y_l\ne\{0\}$ choose
\[
U_l\colon Y_l\to X,\quad V_l\colon X\to Y_l,\quad
V_lU_l=I_{Y_l},\quad
\|U_l\|\|V_l\|<\gamma_X(Y_l)+\eta\le\Lambda_f+\eta.
\]
To make the two norms equal, set
\[
t_l:=\left(\frac{\|V_l\|}{\|U_l\|}\right)^{\frac{1}{2}},
\quad A_l:=t_l U_l,\quad B_l:=t_l^{-1}V_l.
\]
Then
\[
B_lA_l=I_{Y_l},\quad
\|A_l\|=\|B_l\|=\sqrt{\|U_l\|\|V_l\|}<\sqrt{\Lambda_f+\eta}.
\]
For $Y_l=\{0\}$ take $A_l=B_l=0$.

The construction of $\widetilde A,\widetilde B$ in the proof of Theorem~\ref{main} uses only the identities on $Y_l$ and the common norm bound for the two factors. With $\sqrt{\Lambda_f+\eta}$ in place of $K$, we obtain
\[
\widetilde A\colon Y\to X_{\mathcal U},\quad
\widetilde B\colon X_{\mathcal U}\to Y,\quad
\widetilde B\widetilde A=I_Y,\quad
\|\widetilde A\|,\ \|\widetilde B\|\le\sqrt{\Lambda_f+\eta}.
\]
By Lemma~\ref{lem:coordinates}(ii), the separable range $\widetilde A(Y)$ lies in a space $W$ to which Lemma~\ref{lem:embedding} applies. For $\varepsilon>0$ choose $J_W,L_W$ as in that lemma. Then
\[
A:=J_W\widetilde A,\quad B:=(\widetilde B|_W)L_W,\quad
BA=\widetilde B\widetilde A=I_Y,
\]
and hence
\[
\gamma_X(Y)\le\|A\|\|B\|\le(1+\varepsilon)(\Lambda_f+\eta).
\]
Letting first $\varepsilon\downarrow0$ and then $\eta\downarrow0$ proves the result.
\end{proof}

Every uniform bound $C_\ast$ in Theorem~\ref{main} satisfies $C_\ast\ge\Lambda_f$. Conversely, fix $C_\ast>\Lambda_f$. For each closed $Y\subset X$, Corollary~\ref{gamma} implies $\gamma_X(Y)\le\Lambda_f<C_\ast$, so we can choose a factorization with
\[
BA=I_Y,\quad \|A\|\|B\|<C_\ast.
\]
Thus $\Lambda_f$ is the infimum of the uniform bounds. The argument does not show that $C_\ast=\Lambda_f$ is admissible.
\\

\section*{AI declaration}
The author acknowledge the use of AI tools, including GPT-6.2 Astra and GPT-6.3 Astra, for drafting, proof revision and bibliographic checks during the preparation of this manuscript. The author take full responsibility for all mathematical content in the final manuscript.

\end{document}